\documentclass[12pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,booktabs,setspace}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{scaling}{Remark}
\newcommand{\HH}{\mathbb H^n}
\newcommand{\RR}{\mathbb R}

\newcommand{\mathbox}[1]{#1}

\title{Spreading speeds and the Bramson correction for fractional Fisher--KPP equations on hyperbolic space}
\author{Yuanyang Hu\\[0.4em]
{\small School of Mathematics and Statistics, Henan University}\\
{\small 475004 Kaifeng, China}}
\date{December 29, 2026}
\begin{document}
\maketitle
\begin{abstract}
We study the Fisher--KPP equation with diffusion given by the spectral power $(-\Delta_g)^\alpha$ of the Laplace--Beltrami operator on real hyperbolic space of curvature $-1$, with $n\geq2$ and $0<\alpha<1$. For nonzero compactly supported data, solutions converge uniformly to zero if $a=f'(0)\leq((n-1)/2)^{2\alpha}$. Above this threshold, the level sets spread at a finite speed $c_*$ determined by a variational formula with a unique minimizing exponent $\beta_*$. We prove that the geodesic distance of every point on a fixed level from the origin is $c_*t-\frac{3}{2\beta_*}\log t+O(1)$ if and only if $\int_0^{1/2}\log(1/s)(a-f(s)/s)\,ds/s$ is finite. The error is uniform over levels in compact subintervals of $(0,1)$. When the integral diverges, every fixed level falls an unbounded distance behind this position.
\end{abstract}
\noindent\textit{2020 Mathematics Subject Classification.}
Primary 35K57, 35R11; Secondary 35B40, 58J35.\par
\medskip
\noindent\textit{Keywords.} Fisher--KPP equation; hyperbolic space; spectral fractional Laplacian; level sets; Bramson correction.
\section{Introduction and main results}\label{sec:intro}

How far does a population initially confined to a ball spread under fractional diffusion on hyperbolic space? We show that the growth rate at zero and the bottom of the diffusion spectrum determine whether the population dies out or spreads at a finite speed. In the latter case, we characterize the reactions for which the distance travelled by each fixed level agrees with the Bramson formula up to a bounded error.

Let $(\HH,g)$ be real hyperbolic space of dimension $n\geq2$ and sectional curvature $-1$. Write $d(x,y)$ for its geodesic distance and $d\mu(x)$ for its Riemannian volume measure. Fix $o\in\HH$. For $x\in\HH$ and $R>0$, set
\begin{equation}\label{eq:geometry-notation}
 r(x)=d(o,x),\quad B_R(x)=\{y\in\HH:d(x,y)<R\},\quad \rho=\frac{n-1}{2}.
\end{equation}
Write $B_R=B_R(o)$. In local coordinates $(x^1,\ldots,x^n)$, let
$\partial_i=\partial/\partial x^i$, let $(g_{ij})$ and $(g^{ij})$ be the metric matrix and its inverse, and set $|g|=\det(g_{ij})$.
For an open set $\Omega\subseteq\HH$ and $\varphi\in C^2(\Omega)$, the gradient $\nabla_g\varphi$ is characterized by $g(\nabla_g\varphi,X)=X\varphi$ for every smooth vector field $X$ on $\Omega$.
We define the Laplace--Beltrami operator pointwise by
\begin{equation}\label{eq:laplace-coordinate-definition}
 \Delta_g\varphi=|g|^{-1/2}\sum_{i,j=1}^n
 \partial_i\bigl(|g|^{1/2}g^{ij}\partial_j\varphi\bigr)
 \quad\text{for }\varphi\in C^2(\Omega).
\end{equation}
We write $\|\cdot\|_p$ for the norm in $L^p(\HH,d\mu)$ and $C_c^\infty(\HH)$ for the smooth functions of compact support.
Let $H^1(\HH)$ be the completion of $C_c^\infty(\HH)$ in the norm
\[
 \|\varphi\|_{H^1}^2=\int_{\HH}(|\varphi|^2+|\nabla_g\varphi|_g^2)\,d\mu.
\]
On $H^1(\HH)$, define the closed nonnegative form
\begin{equation}\label{eq:dirichlet-form-definition}
 \mathcal E(v,w)=\int_{\HH}g(\nabla_gv,\overline{\nabla_gw})\,d\mu
 \text{ for }v,w\in H^1(\HH).
\end{equation}
The nonnegative self-adjoint operator $L$ associated with $\mathcal E$ on $L^2(\HH,d\mu)$ has domain
\begin{equation}\label{eq:laplace-domain-definition}
 \begin{split}
 D(L)=\{v\in H^1(\HH):\ &\text{there exists }h\in L^2(\HH)\text{ such that}\\
 &\mathcal E(v,w)=\int_{\HH}h\overline w\,d\mu
 \text{ for all }w\in H^1(\HH)\}.
 \end{split}
\end{equation}
For $v\in D(L)$, we set $Lv=h$. The density of $H^1(\HH)$ in $L^2(\HH)$ gives uniqueness of $h$.
By integration by parts, $L\varphi=-\Delta_g\varphi$ for $\varphi\in C_c^\infty(\HH)$.
We use $L$ for this Friedrichs realization of $-\Delta_g$ and reserve $\Delta_g$ for the differential expression in \eqref{eq:laplace-coordinate-definition}.

Let $E_L$ be the projection-valued spectral measure of $L$. The spectrum of $L$ is $[\rho^2,\infty)$, as described by the hyperbolic Fourier transform in \cite[Section 2.2]{BGS}. For $v\in L^2(\HH)$, let $\nu_v$ be the finite positive measure defined by $\nu_v(B)=\|E_L(B)v\|_2^2$ for Borel sets $B\subset[\rho^2,\infty)$. Fix $0<\alpha<1$. We define $A=L^\alpha$ by
\begin{equation}\label{eq:fractional-domain-definition}
 \begin{split}
 D(A)&=\left\{v\in L^2(\HH):
       \int_{[\rho^2,\infty)}\lambda^{2\alpha}\,d\nu_v(\lambda)<\infty\right\},\\
 Av=L^\alpha v&=\int_{[\rho^2,\infty)}\lambda^\alpha\,dE_L(\lambda)v
 \text{ for }v\in D(A).
 \end{split}
\end{equation}
For $P_t=e^{-tA}$ and the spectral bottom $\Lambda$ of $A$, we have
\begin{equation}\label{eq:operator}
 \begin{gathered}
 P_tv=\int_{[\rho^2,\infty)}e^{-t\lambda^\alpha}\,dE_L(\lambda)v
 \text{ for }v\in L^2(\HH),\ t\geq0,\\
 \Lambda=\inf\sigma(A)=\rho^{2\alpha}.
 \end{gathered}
\end{equation}
Here $\sigma(A)$ denotes the spectrum of $A$ on $L^2(\HH,d\mu)$.

Let $H_s=e^{-sL}$ for $s\geq0$. This is the heat semigroup for
$\partial_s w=\Delta_g w$. We extend $H_s$ to bounded measurable functions by integration against its heat kernel for $s>0$ and set $H_0$ equal to the identity. For $t>0$, let $\eta_t(s)$ be the positive probability density on $(0,\infty)$ characterized by
\[
 \int_0^\infty e^{-\lambda s}\eta_t(s)\,ds=e^{-t\lambda^\alpha}
 \text{ for }\lambda\geq0.
\]
On bounded measurable functions we set $P_0$ equal to the identity and use the Markov extension
\begin{equation}\label{eq:bounded-semigroup-definition}
 P_th(x)=\int_0^\infty H_sh(x)\eta_t(s)\,ds
 \text{ for }h\in L^\infty(\HH),\ t>0,\ x\in\HH.
\end{equation}
On $L^2\cap L^\infty$, \eqref{eq:bounded-semigroup-definition} agrees with \eqref{eq:operator}. The operators $P_t$ preserve positivity and satisfy $P_t1=1$. For subordination and kernel representations of $L^\alpha$, see \cite{Getoor,GS,BGS}. Roidos and Shao \cite{RS} study fractional powers and functional inequalities on complete manifolds.

We consider the Cauchy problem
\begin{equation}\label{eq:main-pde}
 \begin{cases}
 u_t+Au=f(u)&\text{ for }t>0,\ x\in\HH,\\
 u(0,x)=u_0(x)&\text{ for }x\in\HH.
 \end{cases}
\end{equation}
Throughout the paper, the reaction $f$ satisfies
\begin{equation}\label{eq:kpp}
 \begin{gathered}
 f\in C^1([0,1]),\quad f(0)=f(1)=0,\quad a=f'(0)>0,\\
 0<f(s)\leq as\text{ for }0<s<1.
 \end{gathered}
\end{equation}
Let $u_0\in L^\infty(\HH)$ satisfy $0\leq u_0\leq1$ almost everywhere. By a mild solution of \eqref{eq:main-pde} we mean a measurable function $u:[0,\infty)\times\HH\to[0,1]$ satisfying $u(0,\cdot)=u_0$ almost everywhere and
\begin{equation}\label{eq:mild-main}
 u(t,\cdot)=P_tu_0+\int_0^tP_{t-s}f(u(s,\cdot))\,ds
 \text{ for }t>0.
\end{equation}
The integral in \eqref{eq:mild-main} is evaluated pointwise using \eqref{eq:bounded-semigroup-definition}. Lemma~\ref{lem:mild-comparison} gives existence and uniqueness, and its proof gives $u(t,\cdot)\to u_0$ in the weak-star topology of $L^\infty(\HH)$ as $t\downarrow0$. For every $t>0$, $u(t,\cdot)$ is continuous and independent of the representative of $u_0$. We identify initial values that agree almost everywhere and use pointwise equality of solutions at positive times. We call $u_0$ nonzero if $\mu(\{x:u_0(x)>0\})>0$. We write $\mathbf1_D$ for the indicator of a measurable set $D$. For $s\in\RR$, write $s_+=\max\{s,0\}$.

Getoor \cite{Getoor} introduced subordinate processes on the hyperbolic plane. Graczyk and St\'os \cite{GS} obtained transition-density estimates on symmetric spaces, and St\'os \cite{Stos} studied stable semigroups on homogeneous trees and hyperbolic spaces. Banica, Gonz\'alez and S\'aez \cite{BGS} developed spectral, integral-kernel and extension descriptions of fractional Laplacians on noncompact manifolds, including $\HH$. In the present normalization, the spectral multiplier of $A$ is $(\rho^2+\xi^2)^\alpha$, where $\xi\in\RR$ is the real spectral parameter.

Fisher \cite{Fisher} and Kolmogorov, Petrovskii and Piskunov \cite{KPP} studied travelling fronts in one space dimension. Aronson and Weinberger \cite{AW} established spreading results for multidimensional reaction--diffusion equations. For the fractional Laplacian on $\RR^n$, Cabr\'e and Roquejoffre \cite[Theorem~1.2]{CR} proved that, under their hypotheses on $f$, nonzero compactly supported data give exponential spreading. For each fixed $\theta\in(0,1)$, the distance from the origin to any point on the level $\theta$ is $\exp((a/(n+2\alpha)+o(1))t)$ as $t\to\infty$. In their proof, one first bounds the solution away from zero in an expanding region and then proves convergence to one in a smaller region.

For local diffusion on $\HH$, Matano, Punzo and Tesei \cite{MPT} studied extinction, propagation and horospheric waves. Gonz\'alez, Gonz\'alvez and Quir\'os \cite{GGQ} treated the critical case and studied convergence to travelling waves for data invariant under a cohomogeneity one group of isometries. For periodic reactions with constant derivative at zero, Hu \cite{HuH} obtained logarithmic corrections for balls, horoballs and tubes about geodesics. 

For nonzero compactly supported data on $\HH$, the spectral fractional equation \eqref{eq:main-pde} exhibits a threshold at $a=\Lambda$. Above this threshold, each fixed level travels a distance linear in time. The change in scale can be seen in the spatial decay of the two heat kernels. At any fixed positive time, the Euclidean fractional heat kernel is comparable to $r^{-n-2\alpha}$ at large distance $r$ \cite{CR}. On $\HH$, the kernel of $P_t$ is comparable to $r^{-1-\alpha}e^{-2\rho r}$ in the same limit by \eqref{eq:fixed-time-tail}. To determine the speed, we estimate the kernel at distances $r=ct$ as $t\to\infty$ and adapt the two steps of \cite{CR} to geodesic balls.

For $0<\theta<1$ and $t>0$, define
\begin{equation}\label{eq:level-definitions}
 E_\theta(t)=\{x\in\HH:u(t,x)\geq\theta\},\qquad
 \Gamma_\theta(t)=\{x\in\HH:u(t,x)=\theta\}.
\end{equation}
At $a=\Lambda$ the exponential factor in the next estimate equals one. The power of $t$ still gives uniform decay for $1\leq p\leq2$.
\begin{theorem}\label{thm:extinction}
Assume \eqref{eq:kpp}, $0\leq u_0\leq1$, and $u_0\in L^p(\HH)$ for some $1\leq p\leq2$. There is a constant $C_1>0$, depending only on $n$, $\alpha$ and $p$, such that
\begin{equation}\label{eq:extinction-estimate}
 \|u(t,\cdot)\|_{L^\infty(\HH)}
 \leq C_1\|u_0\|_{L^p(\HH)}t^{-3/(2p)}e^{(a-\Lambda)t}
 \text{ for }t\geq1.
\end{equation}
If $a\leq\Lambda$, then $u(t,\cdot)\to0$ uniformly on $\HH$ as $t\to\infty$.
\end{theorem}

To determine the spreading speed when $a>\Lambda$, we use the exponential decay rate $I(c)$ of the kernel of $P_t$ at distance $ct$. Set
\begin{equation}\label{eq:rate-definition}
 \begin{split}
 p_\alpha&=\frac{\alpha}{1-\alpha},\qquad D_\alpha=(1-\alpha)\alpha^{\alpha/(1-\alpha)},\\
 I(c)&=\rho c+\min_{q>0}\left\{\rho^2q+\frac{c^2}{4q}+D_\alpha q^{-p_\alpha}\right\}
 \text{ for }c\geq0.
 \end{split}
\end{equation}
For each $c\geq0$, Lemma~\ref{hk:rate} gives a unique minimizer $q(c)>0$ in \eqref{eq:rate-definition}. The same lemma shows that $I$ is continuous and strictly increasing, with $I(0)=\Lambda$ and $I(c)\to\infty$ as $c\to\infty$. For $a>\Lambda$ we can therefore define $c_*>0$ and $\beta_*$ by
\begin{equation}\label{eq:speed-definition}
 I(c_*)=a,\qquad \beta_*=I'(c_*).
\end{equation}
By Lemma~\ref{hk:rate}, $\rho<\beta_*<2\rho$. Lemma~\ref{lem:speed-algebra} gives the variational formula
\begin{equation}\label{eq:speed-variational}
 \mathbox{c_*=\min_{\rho<\beta<2\rho}\frac{a-[\beta(2\rho-\beta)]^\alpha}{\beta}}.
\end{equation}
The minimum in \eqref{eq:speed-variational} is attained exactly at $\beta_*$.

\begin{theorem}\label{thm:spreading}
Assume \eqref{eq:kpp}, $a>\Lambda$, and $0\leq u_0\leq1$. Suppose that $u_0$ is nonzero and vanishes almost everywhere outside some ball $B_{R_0}$. Then
\begin{align}
 \lim_{t\to\infty}\sup_{r(x)\geq ct}u(t,x)&=0&&\text{ for every }c>c_*,\label{eq:outer-spreading}\\
 \lim_{t\to\infty}\sup_{r(x)\leq ct}|u(t,x)-1|&=0&&\text{ for every }0<c<c_* .\label{eq:inner-spreading}
\end{align}
For each $0<\theta<1$ and $0<\varepsilon<c_*$, there is $T>0$ such that
\begin{equation}\label{eq:level-inclusions}
 B_{(c_*-\varepsilon)t}\subset E_\theta(t)\subset B_{(c_*+\varepsilon)t}
 \text{ for }t\geq T.
\end{equation}
Every geodesic ray from $o$ meets $\Gamma_\theta(t)$ for all sufficiently large $t$, and
\begin{equation}\label{eq:level-radius-limit}
 \lim_{t\to\infty}\sup_{x\in\Gamma_\theta(t)}\left|\frac{r(x)}t-c_*\right|=0.
\end{equation}
\end{theorem}

Theorem~\ref{thm:spreading} allows arbitrary support inside $B_{R_0}$. To prove \eqref{eq:inner-spreading}, fix $0<c<\widehat c<c_*$. For any $R,t_0>0$, $u(t_0,\cdot)$ has a positive minimum on $\overline B_R$. By comparison with solutions of a linear equation, we find $\eta,T>0$ such that $u(t_0+kT,\cdot)\geq\eta$ on $B_{R+k\widehat c T}$ for every integer $k\geq0$. The heat kernel gives a positive lower bound between these times on balls expanding at any speed less than $\widehat c$. To pass from a lower bound to convergence to one, we start a solution at a positive constant on a ball and zero outside. As the radius tends to infinity, the value at the center at any fixed time $s$ tends to $p(s)$, where $p$ solves $p'=f(p)$ with the same initial constant. Since $p(s)\to1$ as $s\to\infty$, comparison on balls centered at points with $r(x)\leq ct$ gives \eqref{eq:inner-spreading}.

How far behind $c_*t$ does a fixed level lie? Put $\omega(0)=0$ and set
\begin{equation}\label{eq:logmoment}
 \omega(s)=a-\frac{f(s)}s\quad\text{for }0<s\leq1,\qquad
 \mathcal I_f=\int_0^{1/2}\log(1/s)\,\omega(s)\,\frac{ds}{s}.
\end{equation}
By \eqref{eq:kpp}, $\omega$ is continuous and nonnegative on $[0,1]$. For $a>\Lambda$ set
\begin{equation}\label{eq:front-position}
 \mathbox{R_*(t)=c_*t-\frac{3}{2\beta_*}\log(1+t)}
 \quad\text{for }t\geq0 .
\end{equation}
The coefficient of $\log(1+t)$ is determined by the same exponent $\beta_*$ that minimizes \eqref{eq:speed-variational}. The behaviour of $f$ near zero determines whether every fixed level stays within a bounded distance of $R_*(t)$.

\begin{theorem}
Assume\label{thm:log-upper} the hypotheses of Theorem~\ref{thm:spreading}.
If $\mathcal I_f<\infty$, then for every $0<\theta_1<1$ there are $C_1,T_1>0$ such that
\begin{equation}\label{eq:nonlinear-log-lower}
 \overline B_{R_*(t)-C_1}\subset\{x:u(t,x)>\theta\}
 \quad\text{for }t\geq T_1,\ 0<\theta\leq\theta_1.
\end{equation}
For every $0<\theta_0<1$, whether $\mathcal I_f$ is finite or infinite, there are $C_2,T_2>0$ such that
\begin{equation}\label{eq:nonlinear-log-upper}
 E_\theta(t)\subset B_{R_*(t)+C_2}
 \quad\text{for }t\geq T_2,\ \theta_0\leq\theta<1 .
\end{equation}
Consequently, if $\mathcal I_f<\infty$ and $0<\theta_0\leq\theta_1<1$, then
\begin{equation}\label{br:location}
 \sup_{\theta_0\leq\theta\leq\theta_1}
 \sup_{x\in\Gamma_\theta(t)}
 \left|r(x)-c_*t+\frac{3}{2\beta_*}\log t\right|
 =O(1)\quad\text{as }t\to\infty .
\end{equation}
If $\mathcal I_f=\infty$, then
\begin{equation}\label{br:behind}
 \lim_{t\to\infty}\ \sup_{r(x)\geq R_*(t)-L}u(t,x)=0
 \quad\text{for every } L>0 .
\end{equation}
\end{theorem}

Thus $\mathcal I_f<\infty$ is necessary and sufficient for \eqref{eq:nonlinear-log-lower} at any one fixed level. It holds, for example, if $as-f(s)\leq C_3s^{1+\delta}$ near zero for some $C_3,\delta>0$. For $f(s)=as(1-s)$ one has $\omega(s)=as$. The following family illustrates the role of the logarithmic weight. Given $a>\Lambda$ and $p>0$, set $f_p(0)=0$ and
\begin{equation}\label{br:fp}
 f_p(s)=as\left(1-\frac{1}{(\log(e/s))^p}\right)
 \quad\text{for }0<s\leq1 .
\end{equation}

\begin{proposition}\label{br:example}
Each $f_p$ is concave and satisfies \eqref{eq:kpp}. For $f=f_p$ and nonzero compactly supported $0\leq u_0\leq1$, the estimate \eqref{br:location} holds for $p>2$, and \eqref{br:behind} holds for $0<p\leq2$. If $0<p<1$, then for every $\theta_0\in(0,1)$ there is $T>0$ such that
\begin{equation}\label{br:counter}
 E_\theta(t)\subset B_{c_*t-\frac{at}{2\beta_*(1+2at)^p}}
 \quad\text{for }t\geq T,\ \theta_0\leq\theta<1 .
\end{equation}
\end{proposition}

The logarithmic displacement for the classical one-dimensional equation goes back to Bramson \cite{Bramson}. Bouin and Henderson \cite{BH} studied how logarithmic nonlinearities at zero affect that displacement. For integral operators in one dimension, Graham \cite{Graham} and Roquejoffre \cite{Roq} obtained logarithmic corrections for classes of dispersal kernels. Song \cite{Song} studied how the limiting law of the exponentially tilted jumps affects the shift. For compactly supported even kernels in several dimensions, Roquejoffre and Zhang \cite{RZ} determined the dependence of the level positions on the direction of propagation.

The role of geometry can also be seen in discrete models. For nearest-neighbour diffusion on $\mathbb Z^d$, Hu \cite{HuZ} proved a logarithmic delay along the coordinate axes. On homogeneous trees, \'Alvarez, Murillo-Arcila, Ponce and Pozo \cite{AMPP} obtained the factor $3/2$ for radial compactly supported data and logistic growth.

For the lower bound in Theorem~\ref{thm:log-upper} we restrict the diffusion at integer times to one side of a moving horosphere. Under an exponential change of measure, the signed distance from the moving horosphere is a centred random walk. Over $N$ steps the probability of staying on the prescribed side and returning to a fixed interval is of order $N^{-3/2}$. We control the displacement tangent to the horospheres as well, since the initial data are confined to a ball. The radial derivative estimate in Lemma~\ref{br:slope} then permits integration of $\omega$ at the values taken by the solution, even when $\omega$ oscillates near zero. For the converse we use a nonincreasing solution in one spatial coordinate. A convexity argument converts a positive limit superior in the frame \eqref{eq:front-position} into finiteness of $\mathcal I_f$.

\begin{remark}\label{rem:half}
For $\alpha=1/2$, the expression minimized in \eqref{eq:rate-definition} is $\rho^2q+(1+c^2)/(4q)$. Its minimum occurs at $q=\sqrt{1+c^2}/(2\rho)$. Substitution gives $I(c)=\rho(c+\sqrt{1+c^2})$ for $c\geq0$. Solving $I(c_*)=a$ and evaluating $I'(c_*)$, we obtain
\begin{equation}\label{eq:half-formulas}
 c_*=\frac{a^2-\rho^2}{2a\rho},\qquad
 \beta_*=\frac{2\rho a^2}{a^2+\rho^2}
 \quad\text{for }a>\rho.
\end{equation}
For $f(s)=s(1-s)$ we have $a=1$. If $n=2$ and $\alpha=1/2$, then $\rho=1/2$ and \eqref{eq:half-formulas} gives $c_*=3/4$ for the data in Theorem~\ref{thm:spreading}. If $n\geq3$, then $\rho^{2\alpha}\geq1$ for every $0<\alpha<1$. By Theorem~\ref{thm:extinction}, all compactly supported data in $[0,1]$ then give uniform extinction.
\end{remark}

The speed $c_*$ also determines the exponential growth rate of $\mu(E_\theta(t))$.
\begin{corollary}\label{cor:level-volume}
Under the assumptions of Theorem~\ref{thm:spreading},
\begin{equation}\label{eq:level-volume}
 \lim_{t\to\infty}\frac{\log\mu(E_\theta(t))}{t}=2\rho c_*
 \text{ for every }0<\theta<1.
\end{equation}
\end{corollary}

Suppose $u_0(x)=U_0(r(x))$. Since $P_t$ commutes with every isometry fixing $o$, uniqueness in \eqref{eq:mild-main} gives $u(t,x)=U(t,r(x))$. For $t>0$ and $0<\theta<U(t,0)$, set $R_\theta(t)=\sup\{r\geq0:U(t,r)\geq\theta\}$.
\begin{corollary}\label{cor:radial-levels}
Assume the hypotheses of Theorem~\ref{thm:spreading} and suppose that $U_0$ is nonincreasing. For every $t>0$ and $0<\theta<U(t,0)$, the equation $U(t,r)=\theta$ has the unique solution $r=R_\theta(t)$, and
\begin{equation}\label{eq:radial-levels}
 E_\theta(t)=\overline B_{R_\theta(t)},\qquad
 \Gamma_\theta(t)=\partial B_{R_\theta(t)}.
\end{equation}
For each fixed $0<\theta<1$, $R_\theta(t)$ is defined for all sufficiently large $t$ and $R_\theta(t)/t\to c_*$ as $t\to\infty$. With $\theta_0=\theta$ in \eqref{eq:nonlinear-log-upper}, we have $R_\theta(t)\leq R_*(t)+C_2$ for all sufficiently large $t$. If $\mathcal I_f<\infty$, then $R_\theta(t)=R_*(t)+O(1)$ as $t\to\infty$. If $\mathcal I_f=\infty$, then $R_*(t)-R_\theta(t)\to\infty$ as $t\to\infty$.
\end{corollary}

\begin{scaling}
For $K>0$, the metric $g_K=K^{-1}g$ has sectional curvature $-K$. Distances are multiplied by $K^{-1/2}$ and the volume measure by $K^{-n/2}$. Since $-\Delta_{g_K}=K L$ on smooth compactly supported functions, the Friedrichs realization and spectral calculus give $(-\Delta_{g_K})^\alpha=K^\alpha A$. The time change $\tau=K^\alpha t$ thus replaces $f$ by $K^{-\alpha}f$ in \eqref{eq:main-pde}. The threshold becomes $K^\alpha\Lambda$. For $a>K^\alpha\Lambda$, let $\widehat c$ and $\widehat\beta$ be given by \eqref{eq:speed-definition} with $a$ replaced by $a/K^\alpha$. In the metric $g_K$ the radius in Theorem~\ref{thm:log-upper} is, up to a bounded error,
\[
 K^{\alpha-1/2}\widehat c\,t-\frac{3}{2\sqrt K\,\widehat\beta}\log(1+t)
 \quad\text{for }t\geq0.
\]
Indeed, $|\log(1+K^\alpha t)-\log(1+t)|\leq\alpha|\log K|$ and $\mathcal I_{K^{-\alpha}f}=K^{-\alpha}\mathcal I_f$.
\end{scaling}

\section{The fractional heat kernel}\label{sec:kernel}
In geodesic polar coordinates about $o$, the metric and volume element are
\begin{equation}\label{eq:polar-geometry}
 g=dr^2+\sinh^2r\,g_{\mathbb S^{n-1}},\qquad
 d\mu=(\sinh r)^{n-1}\,dr\,d\omega,
\end{equation}
where $g_{\mathbb S^{n-1}}$ and $d\omega$ are the round metric and surface measure on the unit sphere.
For a radial function $h(x)=\psi(r(x))$ with $\psi\in C^2((0,\infty))$, formulas \eqref{eq:laplace-coordinate-definition} and \eqref{eq:polar-geometry} give
\begin{equation}\label{eq:radial-laplacian}
 \Delta_g h
 =\frac{((\sinh r)^{2\rho}\psi'(r))'}{(\sinh r)^{2\rho}}
 =\psi''(r)+2\rho\coth r\,\psi'(r)
 \quad\text{for }r>0.
\end{equation}
If $h$ is $C^2$ at $o$, then $\psi'(0)=0$ and the limit in \eqref{eq:radial-laplacian} gives $\Delta_g h(o)=n\psi''(0)$.

Write $h_s(d(x,y))$ for the kernel of $H_s=e^{-sL}$. It is positive, symmetric, and invariant under isometries. Let $Z_s$ be Brownian motion on $\HH$ with generator $\Delta_g$ on $C_c^\infty(\HH)$ and transition semigroup $H_s$. Write $\mathbb P_x$ for its law when $Z_0=x$.
To verify conservation of mass, set $\Phi(x)=\cosh r(x)$.
By \eqref{eq:radial-laplacian}, $\Delta_g\Phi=n\Phi$ on $\HH$.
For $R>r(x)$ let $\tau_R$ be the first exit time from $B_R$.
By It\^o's formula, $e^{-n(s\wedge\tau_R)}\Phi(Z_{s\wedge\tau_R})$ is a bounded martingale with initial value $\Phi(x)$. On $\{\tau_R\leq s\}$ its value is at least $e^{-ns}\cosh R$. Hence
\[
 \mathbb P_x(\tau_R\leq s)\leq\frac{e^{ns}\Phi(x)}{\cosh R}
 \quad\text{for }s>0,\ R>r(x).
\]
Letting $R\to\infty$ gives infinite lifetime and hence
\begin{equation}\label{eq:heat-conservation}
 \int_{\HH}h_s(d(x,y))\,d\mu(y)=1\text{ for }s>0,\ x\in\HH.
\end{equation}

The same function $\Phi$ gives uniqueness for the heat equation with bounded continuous data. Let $w$ be the difference of two bounded classical solutions on $[0,T]\times\HH$ with the same continuous initial value. Put $M_T=\sup_{[0,T]\times\HH}|w|$. The function $M_Te^{ns}\Phi(x)/\cosh R$ solves the heat equation and bounds $\pm w$ on the parabolic boundary of $[0,T]\times B_R$. By the maximum principle,
$|w(s,x)|\leq M_Te^{ns}\Phi(x)/\cosh R$ for $0\leq s\leq T$ and $r(x)<R$. Letting $R\to\infty$ gives $w=0$.

The density $\eta_t$ used in \eqref{eq:bounded-semigroup-definition} has Laplace transform
\begin{equation}\label{hk:laplace}
 \int_0^\infty e^{-\lambda s}\eta_t(s)\,ds=e^{-t\lambda^\alpha}
 \quad\text{for }t>0\text{ and }\lambda\geq0.
\end{equation}
The radial kernel $q_t(r)$ of $P_t=e^{-tL^\alpha}$ is
\begin{equation}\label{hk:subordination}
 q_t(r)=\int_0^\infty h_s(r)\eta_t(s)\,ds
 \quad\text{for }t>0\text{ and }r\geq0.
\end{equation}
By the spectral theorem and \eqref{hk:laplace}, $\int_0^\infty H_s\eta_t(s)\,ds=P_t$ on $L^2$. For bounded nonnegative data, Tonelli's theorem in \eqref{eq:bounded-semigroup-definition} gives the kernel \eqref{hk:subordination}. By \eqref{eq:heat-conservation}, $q_t(d(x,\cdot))$ has integral one. For a bounded measurable function $h$, apply the $L^2$ semigroup identity to $h\mathbf1_{B_R}$ and let $R\to\infty$. Dominated convergence in the kernel integrals gives $P_tP_sh=P_{t+s}h$ for $s,t>0$ almost everywhere. Positivity and unit mass give
\begin{equation}\label{eq:markov-properties}
 P_t1=1,\qquad P_t\varphi\geq0\text{ if }\varphi\geq0,
 \qquad \|P_t\varphi\|_\infty\leq\|\varphi\|_\infty
 \text{ for }t\geq0.
\end{equation}
For $1\leq p<\infty$, Jensen's inequality gives $|P_t\varphi|^p\leq P_t|\varphi|^p$. Integration in $x$, symmetry of the kernel and \eqref{eq:markov-properties} yield $\|P_t\varphi\|_p\leq\|\varphi\|_p$. The same argument applies to $H_s$. For $\varphi\in C_c^\infty(\HH)$, integrating $\partial_s H_s\varphi=-H_sL\varphi$ gives
\[
 \|H_s\varphi-\varphi\|_p\leq\min\{s\|L\varphi\|_p,2\|\varphi\|_p\}
 \text{ for }s\geq0.
\]
By \eqref{hk:laplace}, $\eta_t(s)\,ds$ converges weakly to the point mass at zero as $t\downarrow0$. Integrating the last bound against $\eta_t(s)\,ds$ gives $\|P_t\varphi-\varphi\|_p\to0$. By density and the contraction estimate, $P_t$ is strongly continuous on $L^p(\HH)$ for every $1\leq p<\infty$.

By \eqref{hk:subordination}, $q_t(d(x,y))$ is positive, symmetric and invariant under isometries. To check continuity in $(t,r)$ for $t>0$, use \eqref{hk:laplace} to write $q_t(r)=\int_0^\infty h_{t^{1/\alpha}s}(r)\eta_1(s)\,ds$. The heat-kernel estimate of Davies and Mandouvalos \cite{DM} bounds $h_{t^{1/\alpha}s}(r)$ by a constant times $1+s^{-n/2}$ on compact sets of $(t,r)$. This bound is integrable against $\eta_1(s)\,ds$, since for every $\xi>0$ the integral defining the gamma function $\Gamma$ and \eqref{hk:laplace} give
\[
 \int_0^\infty s^{-\xi}\eta_1(s)\,ds
 =\frac{1}{\Gamma(\xi)}\int_0^\infty \lambda^{\xi-1}e^{-\lambda^\alpha}\,d\lambda<\infty.
\]
Dominated convergence now gives continuity of $q_t(r)$.

If $t_j\to t>0$ and $x_j\to x$, the densities $q_{t_j}(d(x_j,\cdot))$ converge pointwise to $q_t(d(x,\cdot))$. They all have mass one, so the convergence holds in $L^1$ by Scheff\'e's lemma. Thus $(t,x)\mapsto P_t\varphi(x)$ is continuous for $t>0$ and every bounded measurable $\varphi$. In particular, the identity $P_tP_s\varphi=P_{t+s}\varphi$ holds at every point for $s,t>0$.

Let $C_0(\HH)$ denote the continuous functions vanishing at infinity. For $\varphi\in C_c(\HH)$, the classical heat-kernel bound in \cite{DM} gives $H_s\varphi\in C_0(\HH)$ for $s>0$. Also $\|H_s\varphi-\varphi\|_\infty\to0$ as $s\downarrow0$, first for smooth $\varphi$ by the bound $s\|L\varphi\|_\infty$ and then by uniform approximation. In \eqref{eq:bounded-semigroup-definition}, dominated convergence as $r(x)\to\infty$ gives $P_t\varphi\in C_0(\HH)$. Weak convergence of $\eta_t(s)\,ds$ to the point mass at zero gives $\|P_t\varphi-\varphi\|_\infty\to0$ as $t\downarrow0$. By \eqref{eq:markov-properties} and density, $P_t$ is a Feller semigroup on $C_0(\HH)$.

The parameters $p_\alpha$, $D_\alpha$ and the function $I$ are defined in \eqref{eq:rate-definition}. Set $\gamma_\alpha=(2-\alpha)/(2(1-\alpha))$ and
\begin{equation}\label{hk:phase}
 F_c(q)=\rho^2q+\frac{c^2}{4q}+D_\alpha q^{-p_\alpha}
 \text{ for }c\geq0,\ q>0.
\end{equation}
With $q(c)$ as in \eqref{eq:rate-definition}, we have $I(c)=\rho c+F_c(q(c))$.

\begin{lemma}\label{hk:rate}
For each $c\geq0$, the function $F_c$ has exactly one minimizer $q(c)>0$. The function $I$ belongs to $C^2([0,\infty))$, is strictly increasing and strictly convex, and satisfies
\begin{equation}\label{hk:rate-duality}
 I(c)=\max_{\rho\leq\beta\leq2\rho}
 \{\beta c+[\beta(2\rho-\beta)]^\alpha\}
 \quad\text{for }c\geq0.
\end{equation}
Moreover,
\begin{equation}\label{hk:rate-values}
 I(0)=\rho^{2\alpha},\qquad
 I'(c)=\rho+\frac{c}{2q(c)},\qquad
 \rho<I'(c)<2\rho\quad\text{for }c>0.
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{hk:phase}, $F_c(q)$ tends to infinity at both endpoints of $(0,\infty)$, and
\[
 F_c''(q)=\frac{c^2}{2q^3}+p_\alpha(p_\alpha+1)D_\alpha q^{-p_\alpha-2}>0
 \quad\text{for }c\geq0\text{ and }q>0.
\]
Thus $q(c)$ exists and is unique. Its defining equation is
\begin{equation}\label{hk:stationarity}
 \rho^2=\frac{c^2}{4q(c)^2}+p_\alpha D_\alpha q(c)^{-p_\alpha-1}
 \quad\text{for }c\geq0.
\end{equation}
Since $F_c''(q(c))>0$, the implicit function theorem applied to $F_c'(q(c))=0$ gives smooth dependence of $q(c)$ on $c$, also at zero by even extension. Hence $I'(c)=\rho+c/(2q(c))$. By \eqref{hk:stationarity}, $0<c/(2q(c))<\rho$ for $c>0$.

Write $\zeta(c)=c/(2q(c))$ and $\beta(c)=\rho+\zeta(c)$. The elementary identity
\begin{equation}\label{hk:scalar-duality}
 \lambda^\alpha=\inf_{q>0}\{\lambda q+D_\alpha q^{-p_\alpha}\}
 \quad\text{for }\lambda\geq0
\end{equation}
follows by minimization. For $\lambda>0$ the unique minimizer is $q=\alpha\lambda^{\alpha-1}$, and for $\lambda=0$ the infimum is approached as $q\to\infty$. Set $j(\beta)=[\beta(2\rho-\beta)]^\alpha$ for $0\leq\beta\leq2\rho$. If $\beta=\rho+\zeta$ with $0\leq\zeta\leq\rho$, then \eqref{hk:scalar-duality} gives
\[
 \beta c+j(\beta)
 \leq \rho c+\zeta c+(\rho^2-\zeta^2)q+D_\alpha q^{-p_\alpha}
 \leq \rho c+F_c(q)\quad\text{for }q>0.
\]
The second inequality follows from $(2q\zeta-c)^2\geq0$. At $q=q(c)$ and $\zeta=\zeta(c)$, equality holds in both inequalities, since \eqref{hk:stationarity} is the minimizing equation for $\lambda=\rho^2-\zeta(c)^2$. This proves \eqref{hk:rate-duality}.

For $0<\beta<2\rho$, direct differentiation gives
\[
 j''(\beta)=\alpha(\alpha-1)[\beta(2\rho-\beta)]^{\alpha-2}(2\rho-2\beta)^2
 -2\alpha[\beta(2\rho-\beta)]^{\alpha-1}<0.
\]
Thus $\beta(c)$ uniquely maximizes $\beta\mapsto\beta c+j(\beta)$ on $[\rho,2\rho]$. For $c>0$ the maximizer is interior, so $c+j'(\beta(c))=0$. Since $I'(c)=\beta(c)$, differentiation gives $I''(c)=-1/j''(\beta(c))>0$. At $c=0$ we have $\beta(0)=\rho$, and continuity gives $I''(0)=-1/j''(\rho)>0$. Finally, \eqref{hk:scalar-duality} at $\lambda=\rho^2$ yields $I(0)=\rho^{2\alpha}$.
\end{proof}

\begin{lemma}\label{lem:speed-algebra}
If $a>\Lambda$, the numbers $c_*$ and $\beta_*$ in \eqref{eq:speed-definition} satisfy \eqref{eq:speed-variational}. The minimum is unique. Moreover, $c_*$ is strictly increasing as a function of $a$, with
\begin{equation}\label{eq:speed-derivative}
 \frac{dc_*}{da}=\frac1{\beta_*}.
\end{equation}
\end{lemma}
\begin{proof}
At $c=c_*$, \eqref{hk:rate-duality} gives $a\geq\beta c_*+[\beta(2\rho-\beta)]^\alpha$ for $\rho\leq\beta\leq2\rho$. By the equality condition in the proof of Lemma~\ref{hk:rate}, equality holds exactly at $\beta=I'(c_*)=\beta_*$. Since $\rho<\beta_*<2\rho$, division by $\beta$ gives \eqref{eq:speed-variational} and uniqueness of its minimizer. Differentiating $I(c_*)=a$ yields \eqref{eq:speed-derivative}, and $1/\beta_*>0$ gives strict monotonicity.
\end{proof}

We write $U\asymp V$ for positive functions if $U/V$ is bounded above and below by positive constants throughout the indicated range. Unless indicated otherwise, these constants depend only on $n$ and $\alpha$. We use numbered constants locally in each result and its proof unless we refer explicitly to a constant from another result. Davies and Mandouvalos \cite[Theorem~3.1]{DM} proved that
\begin{equation}\label{hk:classical-bound}
 h_s(r)\asymp s^{-n/2}(1+r)(1+r+s)^{(n-3)/2}
 e^{-\rho^2s-\rho r-r^2/(4s)}
 \quad\text{for }s>0\text{ and }r\geq0.
\end{equation}

The following bound is the real-hyperbolic specialization of \cite[Theorem 4.3]{GS}, with the stable index there equal to $2\alpha$. We include the reduction with constants uniform for bounded $r/t$.
\begin{lemma}\label{hk:ballistic}
For every $M>0$, there are constants $C_1,C_2>0$, depending only on $n$, $\alpha$ and $M$, such that
\begin{equation}\label{hk:ballistic-bound}
 C_1(1+r)t^{-3/2}e^{-tI(r/t)}\leq q_t(r)\leq
 C_2(1+r)t^{-3/2}e^{-tI(r/t)}
 \quad\text{for }t\geq1\text{ and }0\leq r\leq Mt.
\end{equation}
\end{lemma}
\begin{proof}
For the normalization in \eqref{hk:laplace}, the stable density estimates of Graczyk and St\'os \cite[Section 3, formulas (6)--(9)]{GS}, with index $2\alpha$, read
\begin{equation}\label{hk:stable-small}
 \eta_t(s)\asymp t^{1/[2(1-\alpha)]}s^{-\gamma_\alpha}
 e^{-D_\alpha t^{1/(1-\alpha)}s^{-p_\alpha}}
 \quad\text{for }t>0\text{ and }0<s\leq t^{1/\alpha},
\end{equation}
and
\begin{equation}\label{hk:stable-large}
 \eta_t(s)\asymp ts^{-1-\alpha}
 \quad\text{for }t>0\text{ and }s\geq t^{1/\alpha}.
\end{equation}
With $s=tq$, the two ranges meet at $q=t^{(1-\alpha)/\alpha}$.

Fix $M>0$. By \eqref{hk:stationarity}, choose $0<\delta<q_+$ such that $2\delta\leq q(c)\leq q_+/2$ for $0\leq c\leq M$. On $[0,M]\times[\delta,q_+]$, $F_c''$ has positive lower and finite upper bounds. Taylor's formula therefore gives constants $C_3,C_4>0$ such that
\begin{equation}\label{hk:quadratic}
 C_3|q-q(c)|^2\leq F_c(q)-F_c(q(c))\leq C_4|q-q(c)|^2
 \quad\text{for }0\leq c\leq M\text{ and }\delta\leq q\leq q_+.
\end{equation}
Comparing with Gaussian integrals, we obtain
\begin{equation}\label{hk:laplace-integral}
 \int_\delta^{q_+} e^{-tF_c(q)}\,dq\asymp t^{-1/2}e^{-tF_c(q(c))}
 \quad\text{for }t\geq1\text{ and }0\leq c\leq M.
\end{equation}
For the upper bound we integrate the Gaussian with exponent $-tC_3|q-q(c)|^2$ over $\RR$. For the lower bound we restrict to $|q-q(c)|\leq\delta t^{-1/2}$, where $t(F_c(q)-F_c(q(c)))\leq C_4\delta^2$. Both constants in \eqref{hk:laplace-integral} may depend on $M$.

Put $r=ct$ and $s=tq$ in \eqref{hk:subordination}. Once $t^{(1-\alpha)/\alpha}\geq q_+$, \eqref{hk:classical-bound} and \eqref{hk:stable-small} show that the integral over $\delta\leq q\leq q_+$ is comparable, uniformly in $c\in[0,M]$, to
\begin{equation}\label{hk:main-integral}
 (1+ct)t^{-1}e^{-\rho ct}
 \int_\delta^{q_+} q^{-n/2-\gamma_\alpha}(t^{-1}+c+q)^{(n-3)/2}e^{-tF_c(q)}\,dq.
\end{equation}
For $\delta\leq q\leq q_+$, $0\leq c\leq M$ and $t\geq1$, both $q$ and $t^{-1}+c+q$ lie in $[\delta,1+M+q_+]$. Since $\rho c+F_c(q(c))=I(c)$, \eqref{hk:laplace-integral} shows that \eqref{hk:main-integral} is comparable to $(1+ct)t^{-3/2}e^{-tI(c)}$ uniformly for $0\leq c\leq M$.

To estimate the remaining contributions, first observe that $F_c(q(c))$ is bounded on $[0,M]$. After decreasing $\delta$ and increasing $q_+$, we may arrange that
\begin{align*}
 F_c(q)-F_c(q(c))&\geq1+\tfrac12D_\alpha q^{-p_\alpha}
 &&\text{for }0<q<\delta\text{ and }0\leq c\leq M,\\
 F_c(q)-F_c(q(c))&\geq1+\tfrac12\rho^2q
 &&\text{for }q>q_+\text{ and }0\leq c\leq M.
\end{align*}
For $q<\delta$ or $q_+<q\leq t^{(1-\alpha)/\alpha}$, the factors preceding $e^{-tF_c(q)}$ inside the integral in \eqref{hk:main-integral} are bounded by a constant times $(q+q^{-1})^N$ for some $N=N(n,\alpha)>0$. This power is integrable near zero after multiplication by $e^{-D_\alpha q^{-p_\alpha}/2}$ and at infinity after multiplication by $e^{-\rho^2q/2}$. The two bounds for $F_c(q)-F_c(q(c))$ therefore bound the sum of the two contributions to $q_t(ct)$ by
\[
 C_5(1+ct)t^{-1}e^{-\rho ct-tF_c(q(c))-t}.
\]
Since $t^{1/2}e^{-t}\leq1$ for $t\geq1$, this is at most $C_5(1+ct)t^{-3/2}e^{-tI(c)}$.

For the integral over $s\geq t^{1/\alpha}$, set $T=t^{(1-\alpha)/\alpha}$. By \eqref{hk:classical-bound} and \eqref{hk:stable-large}, this integral is at most
\[
 C_6(1+ct)t^{-1/2-\alpha}e^{-\rho ct}
 \int_T^\infty q^{-n/2-1-\alpha}(t^{-1}+c+q)^{(n-3)/2}
 e^{-t(\rho^2q+c^2/(4q))}\,dq.
\]
For $q\geq T>q_+$, we have $tD_\alpha q^{-p_\alpha}\leq D_\alpha$. The bound for $q>q_+$ therefore gives
\[
 t\left(\rho^2q+\frac{c^2}{4q}\right)
 \geq t F_c(q(c))+t+\frac{t\rho^2q}{2}-D_\alpha.
\]
After integration in $q$, the ratio of the last contribution to $(1+ct)t^{-3/2}e^{-tI(c)}$ is bounded by a constant times $t^{1-\alpha}e^{-t}$. This proves \eqref{hk:ballistic-bound} for $t\geq t_0$ with $t_0$ independent of $c\in[0,M]$. On the compact set $1\leq t\leq t_0$, $0\leq r\leq Mt$, the ratio $q_t(r)/[(1+r)t^{-3/2}e^{-tI(r/t)}]$ is continuous and strictly positive, which completes the proof.
\end{proof}

For the upper spreading estimate, set
\begin{equation}\label{eq:weight-definition}
 W_\beta(x)=(\cosh r(x))^{-\beta},\quad \kappa_\beta=\beta(2\rho-\beta)
 \quad\text{for }x\in\HH,\ 0<\beta<2\rho.
\end{equation}
\begin{lemma}\label{hk:weighted}
For every $0<\beta<2\rho$, the function $W_\beta$ in \eqref{eq:weight-definition} satisfies
\begin{equation}\label{hk:weight-bound}
 P_tW_\beta(x)\leq e^{-t\kappa_\beta^\alpha}W_\beta(x)
 \text{ for }t\geq0,\ x\in\HH.
\end{equation}
\end{lemma}
\begin{proof}
The function $W_\beta$ is smooth and bounded, with bounded first and second covariant derivatives. We use the bounded extensions of $H_s$ and $P_t$. Applying \eqref{eq:radial-laplacian} pointwise gives
\begin{equation}\label{eq:smooth-weight-calculation}
 -\Delta_gW_\beta=\beta\left[2\rho-\beta+(\beta+1)\operatorname{sech}^2r\right]W_\beta
 \geq\kappa_\beta W_\beta\text{ on }\HH.
\end{equation}
Smoothness of $W_\beta$ extends the identity to $o$. Under $\mathbb P_x$ the drift of $e^{\kappa_\beta s}W_\beta(Z_s)$ is $e^{\kappa_\beta s}(\Delta_g W_\beta+\kappa_\beta W_\beta)(Z_s)\leq0$ by \eqref{eq:smooth-weight-calculation}. Apply It\^o's formula up to $s\wedge\tau_N$, where $\tau_N$ is the first exit time from $B_N$. The stopped variables are bounded by $e^{\kappa_\beta s}$ for fixed $s$, and $\tau_N\to\infty$ almost surely by the exit estimate preceding \eqref{eq:heat-conservation}. Dominated convergence gives
\[
 H_sW_\beta(x)\leq e^{-s\kappa_\beta}W_\beta(x)
 \text{ for }s\geq0,\ x\in\HH.
\]
Integrating against $\eta_t(s)$ and using \eqref{hk:laplace} proves \eqref{hk:weight-bound}.
\end{proof}

\begin{lemma}\label{lem:kernel-smoothing}
For each $1\leq p\leq2$, there is $C_{11}>0$, depending on $n$, $\alpha$ and $p$, such that
\begin{equation}\label{eq:kernel-smoothing}
 \|P_th\|_\infty\leq C_{11}t^{-3/(2p)}e^{-\Lambda t}\|h\|_p
 \text{ for }t\geq1,\ h\in L^p(\HH).
\end{equation}
The norms in this statement are taken with respect to $d\mu$.
\end{lemma}
\begin{proof}
Taking $r=0$ in \eqref{hk:ballistic-bound} and using $I(0)=\Lambda$ gives
\begin{equation}\label{eq:kernel-diagonal}
 C_{12}t^{-3/2}e^{-\Lambda t}\leq q_t(0)\leq C_{13}t^{-3/2}e^{-\Lambda t}
 \text{ for }t\geq1
\end{equation}
for positive constants $C_{12},C_{13}$. We use the kernel identity also on the diagonal. By \eqref{hk:subordination} and Tonelli's theorem, we can integrate the classical heat kernel identity at times $s_1,s_2>0$ against $\eta_{t/2}(s_1)\eta_{t/2}(s_2)\,ds_1\,ds_2$. By \eqref{hk:laplace}, the sum $s_1+s_2$ has density $\eta_t$ under this product measure. Hence, for every $x,y\in\HH$,
\[
 q_t(d(x,y))=\int_{\HH}q_{t/2}(d(x,z))q_{t/2}(d(y,z))\,d\mu(z)
 \text{ for }t>0.
\]
By Cauchy--Schwarz and isometry invariance,
\begin{equation}\label{eq:kernel-maximum}
 q_t(d(x,y))\leq q_t(0),\qquad
 \|q_t(d(x,\cdot))\|_2^2=q_{2t}(0)
 \text{ for }t>0,\ x,y\in\HH.
\end{equation}
Let $p'$ be conjugate to $p$, with $p'=\infty$ if $p=1$. Since $2\leq p'\leq\infty$, interpolation between $L^2$ and $L^\infty$ in \eqref{eq:kernel-maximum}, followed by \eqref{eq:kernel-diagonal} at times $t$ and $2t$, gives
\[
 \|q_t(d(x,\cdot))\|_{p'}
 \leq q_t(0)^{1-2/p'}q_{2t}(0)^{1/p'}
 \leq C_{11}t^{-3/(2p)}e^{-\Lambda t}
 \text{ for }t\geq1.
\]
H\"older's inequality in the kernel representation of $P_th$ now proves \eqref{eq:kernel-smoothing}.
\end{proof}

\subsection*{The integral kernel and spatial tails}

We compare the integral kernel of $A$ away from the diagonal with the heat kernel $q_\tau$ at a fixed time $\tau>0$. Define
\begin{equation}\label{eq:jump-definition}
 \mathfrak c_\alpha=\frac{\alpha}{\Gamma(1-\alpha)},\qquad
 J_\alpha(r)=\mathfrak c_\alpha\int_0^\infty h_s(r)\frac{ds}{s^{1+\alpha}}
 \text{ for }r>0.
\end{equation}
The bounds on $J_\alpha$ near zero and at infinity also follow from the kernel asymptotics in \cite[Theorem 2.4]{BGS}.

\begin{lemma}\label{lem:jump-tail}
There are constants $C_{15},C_{16},C_{17},C_{18}>0$, depending only on $n$ and $\alpha$, such that
\begin{align}
 C_{15}r^{-n-2\alpha}\leq J_\alpha(r)&\leq C_{16}r^{-n-2\alpha}
 &&\text{ for }0<r\leq1,\label{eq:jump-near}\\
 C_{17}r^{-1-\alpha}e^{-2\rho r}\leq J_\alpha(r)&\leq C_{18}r^{-1-\alpha}e^{-2\rho r}
 &&\text{ for }r\geq1.\label{eq:jump-far}
\end{align}
For each fixed $\tau>0$, there are $C_{19},C_{20}>0$, depending on $n$, $\alpha$ and $\tau$, such that
\begin{equation}\label{eq:fixed-time-tail}
 C_{19}r^{-1-\alpha}e^{-2\rho r}\leq q_\tau(r)
 \leq C_{20}r^{-1-\alpha}e^{-2\rho r}\text{ for }r\geq1.
\end{equation}
\end{lemma}
\begin{proof}
For $0<r\leq1$ and $0<s\leq1$, the factors multiplying $s^{-n/2}e^{-r^2/(4s)}$ in \eqref{hk:classical-bound} are bounded above and below by positive constants. Thus the part of \eqref{eq:jump-definition} over $s\in(0,1)$ is comparable with
\[
 \int_0^1s^{-n/2-1-\alpha}e^{-r^2/(4s)}\,ds
 =4^{n/2+\alpha}r^{-n-2\alpha}
 \int_{r^2/4}^\infty z^{n/2+\alpha-1}e^{-z}\,dz.
\]
The last integral is bounded above and below by positive constants for $0<r\leq1$. The contribution from $s\geq1$ is bounded uniformly in this range, by the exponential factor $e^{-\rho^2s}$ in \eqref{hk:classical-bound}. Since $r^{-n-2\alpha}\geq1$, this proves \eqref{eq:jump-near}.

For $q>0$ put $G(q)=\rho^2q+1/(4q)$ and $w(q)=q^{-n/2-1-\alpha}(1+q)^{(n-3)/2}$. For $r\geq1$, the substitution $s=rq$ in \eqref{eq:jump-definition} and the heat-kernel bounds \eqref{hk:classical-bound} give
\begin{equation}\label{eq:jump-laplace}
 J_\alpha(r)\asymp r^{-\alpha-1/2}e^{-\rho r}
 \int_0^\infty w(q)e^{-rG(q)}\,dq\quad\text{for }r\geq1.
\end{equation}
Put $q_0=1/(2\rho)$. Since $G(q)-\rho=\rho^2(q-q_0)^2/q$, on $[q_0/2,2q_0]$ we have $G(q)-\rho\asymp(q-q_0)^2$ and $w(q)\asymp1$. Comparison with Gaussian integrals gives
\[
 \int_{q_0/2}^{2q_0}w(q)e^{-rG(q)}\,dq\asymp r^{-1/2}e^{-\rho r}
 \quad\text{for }r\geq1.
\]
For the lower bound one can integrate over $|q-q_0|\leq q_0/(2\sqrt r)$. Outside $[q_0/2,2q_0]$ we have $G(q)\geq5\rho/4$. Since $\int_0^\infty w(q)e^{-G(q)}\,dq<\infty$, the integral over the complement is at most $e^{-5\rho(r-1)/4}\int_0^\infty w(q)e^{-G(q)}\,dq$. Substitution in \eqref{eq:jump-laplace} proves \eqref{eq:jump-far}.

The stable-density bounds \eqref{hk:stable-small}--\eqref{hk:stable-large} imply a global upper bound
\begin{equation}\label{eq:stable-global-tail}
 \eta_\tau(s)\leq C_{23}\tau s^{-1-\alpha}\text{ for }s>0.
\end{equation}
Set $z=s/\tau^{1/\alpha}$. For $0<z\leq1$, it follows from \eqref{hk:stable-small} that
\[
 \frac{\eta_\tau(s)}{\tau s^{-1-\alpha}}
 \asymp z^{1+\alpha-\gamma_\alpha}e^{-D_\alpha z^{-p_\alpha}}.
\]
The right-hand side is bounded for $0<z\leq1$. For $z\geq1$ use \eqref{hk:stable-large}. By \eqref{hk:subordination} and \eqref{eq:jump-definition}, \eqref{eq:stable-global-tail} gives $q_\tau(r)\leq C_{23}\tau J_\alpha(r)/\mathfrak c_\alpha$. The upper estimate in \eqref{eq:fixed-time-tail} follows from \eqref{eq:jump-far}.

For the lower bound set $R_1=\max\{1,2\tau^{1/\alpha}/q_0\}$. If $r\geq R_1$ and $q_0/2\leq q\leq2q_0$, then $s=rq\geq\tau^{1/\alpha}$ and \eqref{hk:stable-large} gives $\eta_\tau(s)\geq C_{24}\tau s^{-1-\alpha}$. Restrict \eqref{hk:subordination} to these values of $s$. The lower bound for the integral over $[q_0/2,2q_0]$ gives $q_\tau(r)\geq C_{19}r^{-1-\alpha}e^{-2\rho r}$ for $r\geq R_1$. The positive continuous function $r^{1+\alpha}e^{2\rho r}q_\tau(r)$ has a positive minimum on $[1,R_1]$, so we may decrease $C_{19}$ to obtain \eqref{eq:fixed-time-tail}.
\end{proof}

For $\varphi\in C_c^\infty(\HH)$, the spectral identity
$\lambda^\alpha=\mathfrak c_\alpha\int_0^\infty(1-e^{-s\lambda})s^{-1-\alpha}\,ds$ for $\lambda\geq0$ gives
\[
 A\varphi(x)=\operatorname{p.v.}\!\int_{\HH}(\varphi(x)-\varphi(y))J_\alpha(d(x,y))\,d\mu(y)
 \quad\text{for }x\in\HH.
\]
Indeed, the integral of $\varphi-H_s\varphi$ against $\mathfrak c_\alpha s^{-1-\alpha}\,ds$ converges in $L^2$ by the bound $\min(s\|L\varphi\|_2,2\|\varphi\|_2)$. Pairing opposite geodesic directions gives a second difference bounded by a constant times $\min(r^2,1)$. By \eqref{eq:jump-near}--\eqref{eq:jump-far} and \eqref{eq:polar-geometry}, this bound is integrable against the kernel. Fubini's theorem and dominated convergence therefore give the stated continuous representative.

\section{Extinction and spreading}\label{sec:nonlinear}

By \eqref{eq:bounded-semigroup-definition} and \eqref{hk:subordination}, the action of $P_t$ on bounded measurable functions is given by
\begin{equation}\label{eq:nonlinear-semigroup}
 P_th(x)=\int_{\mathbb H^n}q_t(d(x,y))h(y)\,d\mu(y),
 \qquad P_t1=1,
\end{equation}
for $t>0$ and bounded measurable $h$. In particular, $P_th$ is continuous in $x$ for $t>0$ and $P_t$ commutes with isometries. Recall from \eqref{eq:kpp} that $f\in C^1([0,1])$ and
\begin{equation}\label{eq:nonlinear-f}
 f(0)=f(1)=0,\qquad 0<f(s)\le as\quad\text{for }0<s<1,
 \qquad a=f'(0)>0.
\end{equation}
Set $M=\max_{0\leq s\leq1}|f'(s)|$. Throughout this section $0\leq u_0\leq1$ almost everywhere.

\begin{lemma}\label{lem:mild-comparison}
Problem \eqref{eq:main-pde} has a unique bounded mild solution $u$, and $0\leq u\leq1$. Let $w$ solve the same problem with initial value $w_0$ satisfying $0\leq w_0\leq1$ almost everywhere. Then
\begin{equation}\label{eq:mild-lipschitz}
 |u(t,x)-w(t,x)|\le e^{Mt}P_t|u_0-w_0|(x)
 \quad\text{for }t>0\text{ and }x\in\mathbb H^n,
\end{equation}
and $u_0\leq w_0$ almost everywhere implies $u(t,x)\leq w(t,x)$ for all $t>0$ and $x\in\HH$. Moreover,
\begin{equation}\label{eq:linear-sandwich}
 P_tu_0(x)\le u(t,x)\le e^{at}P_tu_0(x)
 \quad\text{for }t>0\text{ and }x\in\mathbb H^n.
\end{equation}
For every $t>0$, $u(t,\cdot)$ is continuous on $\HH$. If $u_0$ is nonzero, then $u(t,x)>0$ for all $t>0$ and $x\in\HH$.
\end{lemma}

\begin{proof}
Extend $f$ to a globally Lipschitz function $\widetilde f$ on $\mathbb R$ by setting $\widetilde f(s)=0$ for $s\notin[0,1]$. Since $f(0)=f(1)=0$, the Lipschitz constant of $\widetilde f$ is at most $M$. The equation for a mild solution is
\begin{equation}\label{eq:mild-identity}
 u(t,x)=P_tu_0(x)+\int_0^tP_{t-s}\widetilde f(u(s,\cdot))(x)\,ds
 \quad\text{for }t>0\text{ and }x\in\mathbb H^n.
\end{equation}
Choose a Borel representative of $u_0$ with values in $[0,1]$. For $T>0$ use the right-hand side of \eqref{eq:mild-identity} for $0<t\leq T$ and assign the value $u_0$ at $t=0$. This defines a map on the space of bounded Borel functions on $[0,T]\times\HH$ with the supremum norm. By \eqref{eq:markov-properties} its Lipschitz constant is at most $MT$. Since $M\geq a>0$, we may fix $T<1/(2M)$. The contraction principle yields a unique solution on $[0,T]$. The semigroup identity allows us to restart at $T$ with data $u(T,\cdot)$. Repetition gives a solution bounded on each finite time interval. All time integrals are pointwise integrals by \eqref{eq:nonlinear-semigroup}.

For $\psi\in L^1(\HH)$, symmetry and strong continuity of $P_t$ on $L^1(\HH)$ give
\[
 \int_{\HH}(P_tu_0-u_0)\psi\,d\mu
 =\int_{\HH}u_0(P_t\psi-\psi)\,d\mu\to0\text{ as }t\downarrow0.
\]
The time integral in \eqref{eq:mild-identity} has $L^\infty(\HH)$ norm at most $t\|\widetilde f\|_\infty$. Thus $u(t,\cdot)\to u_0$ in the weak-star topology of $L^\infty(\HH)$ as $t\downarrow0$.

For $s\in\RR$, set $f_M(s)=\widetilde f(s)+Ms$. Then $f_M$ is nondecreasing and has Lipschitz constant at most $2M$. Variation of constants gives the equivalent identity
\begin{equation}\label{eq:shifted-mild}
 u(t,x)=e^{-Mt}P_tu_0(x)
 +\int_0^te^{-M(t-s)}P_{t-s}f_M(u(s,\cdot))(x)\,ds
 \quad\text{for }t>0,\ x\in\HH.
\end{equation}
To obtain \eqref{eq:shifted-mild}, substitute \eqref{eq:mild-identity} in the term $Mu$ under the integral and use Fubini's theorem with $P_{t-s}P_{s-r}=P_{t-r}$. The inverse substitution gives \eqref{eq:mild-identity}. On $[0,T]$ the map in \eqref{eq:shifted-mild} has Lipschitz constant at most $2MT<1$. For $u_0\leq w_0$ almost everywhere, start the two iterations at zero. Positivity of $P_t$ and monotonicity of $f_M$ preserve the order at each step for $t>0$. Passing to the limit and restarting at each multiple of $T$ proves comparison. Since $P_t1=1$ and $f(0)=f(1)=0$, the constant solutions zero and one give $0\leq u\leq1$. Thus $\widetilde f(u)=f(u)$.

Subtracting the mild identities for $u$ and $w$ and using $|f(u)-f(w)|\leq M|u-w|$, we obtain
\begin{equation}\label{eq:comparison-volterra}
 |u(t,x)-w(t,x)|\le P_t|u_0-w_0|(x)
 +M\int_0^tP_{t-s}|u(s,\cdot)-w(s,\cdot)|(x)\,ds.
\end{equation}
Iteration of \eqref{eq:comparison-volterra}, followed by the semigroup identity, bounds the first $N$ terms by
\[
 \left(\sum_{j=0}^{N-1}\frac{(Mt)^j}{j!}\right)P_t|u_0-w_0|(x).
\]
The remaining term is at most $(Mt)^N/N!$, since both solutions take values in $[0,1]$. Letting $N\to\infty$ proves \eqref{eq:mild-lipschitz}. In particular, for initial data equal almost everywhere, all bounded measurable solutions of the integral identity agree at every positive time.

The first inequality in \eqref{eq:linear-sandwich} follows from \eqref{eq:mild-identity} because $f\ge0$ on $[0,1]$. For the second inequality, variation of constants with the semigroup $e^{at}P_t$ gives
\[
 u(t,x)=e^{at}P_tu_0(x)
 -\int_0^te^{a(t-s)}P_{t-s}\big[au(s,\cdot)-f(u(s,\cdot))\big](x)\,ds.
\]
By \eqref{eq:nonlinear-f}, the integrand is nonnegative, and the desired upper bound follows.

To check continuity at $(t,x)$ with $t>0$, fix $T>t$ and integrate over $[0,T]$ in \eqref{eq:mild-identity}, setting the integrand equal to zero for $s\geq t$. For each $s\ne t$, continuity at $(t,x)$ of this integrand follows from the $L^1$ continuity of the kernel proved in Section~\ref{sec:kernel}. Its absolute value is at most $\max_{[0,1]}|f|$. Dominated convergence therefore gives joint continuity for positive times. If $u_0$ is nonzero, strict positivity of $q_t$ gives $P_tu_0(x)>0$ for every $x$, so \eqref{eq:linear-sandwich} gives $u(t,x)>0$.
\end{proof}

For $T>0$ we call a measurable function $z:[0,T]\times\HH\to[0,1]$ a mild subsolution of \eqref{eq:main-pde} if
\[
 z(t,\cdot)\le e^{-Mt}P_tz(0,\cdot)
 +\int_0^te^{-M(t-s)}P_{t-s}\big[f(z(s,\cdot))+Mz(s,\cdot)\big]\,ds
 \quad\text{for }0\le t\le T.
\]
If $z(0,\cdot)\leq u_0$ almost everywhere, start the iteration in \eqref{eq:shifted-mild} at $z$. The first iterate dominates $z$ at positive times, hence so do all later iterates. On any fixed interval $[0,T]$ the difference between the $N$th iterate and $u$ is bounded in supremum norm by $(2MT)^N/N!$, by repeated time integration and $|u-z|\leq1$. Letting $N\to\infty$ gives $z(t,x)\leq u(t,x)$ for $0<t\leq T$.

Following Cabr\'e and Roquejoffre \cite[Sections 3--4]{CR}, we compare $u$ on a fixed time interval with a solution of a linear equation whose growth rate is smaller than $a$. Here the initial value of the linear solution is a multiple of the indicator of a geodesic ball.
\begin{lemma}\label{lem:small-linear-subsolution}
Let $a_0\in(0,a)$. Choose $\delta\in(0,1)$ so that
\begin{equation}\label{eq:small-reaction-lower}
 f(s)\ge a_0s\quad\text{for }0\le s\le\delta.
\end{equation}
For $R,T>0$, $y\in\mathbb H^n$, and $0<\eta\le\delta e^{-a_0T}$, define
\begin{equation}\label{eq:small-linear-definition}
 z_y(s,x)=\eta e^{a_0s}P_s\mathbf1_{B_R(y)}(x)
 \quad\text{for }0\le s\le T\text{ and }x\in\mathbb H^n.
\end{equation}
Then $z_y$ is a mild subsolution with values in $[0,\delta]$ on $[0,T]\times\mathbb H^n$.
\end{lemma}

\begin{proof}
By conservativeness and positivity in \eqref{eq:nonlinear-semigroup}, $z_y$ in \eqref{eq:small-linear-definition} satisfies $0\le z_y(s,x)\le\eta e^{a_0T}\le\delta$. The semigroup identity gives
\[
 z_y(s,\cdot)=\eta e^{-Ms}P_s\mathbf1_{B_R(y)}
 +\int_0^se^{-M(s-\tau)}P_{s-\tau}\big[(a_0+M)z_y(\tau,\cdot)\big]\,d\tau
 \quad\text{for }0\le s\le T.
\]
Since $0\leq z_y\leq\delta$, \eqref{eq:small-reaction-lower} gives $(a_0+M)z_y\leq f(z_y)+Mz_y$. Positivity of $P_{s-\tau}$ gives the mild subsolution inequality.
\end{proof}

We shall use the following uniform lower bound in the iteration.
\begin{equation}\label{eq:kernel-iteration-hypothesis}
 \liminf_{t\to\infty}\frac1t
 \log\left(\inf_{0\le r\le ct+2R}q_t(r)\right)\ge-I(c)
 \quad\text{for every }c>0\text{ and }R>0.
\end{equation}
To see this, apply \eqref{hk:ballistic-bound} with $M=c+2R$. Since $I$ is increasing, we obtain
\[
 \inf_{0\le r\le ct+2R}q_t(r)\ge C_1t^{-3/2}e^{-tI(c+2R/t)}
 \quad\text{for }t\ge1.
\]
Taking logarithms and using the continuity of $I$ gives \eqref{eq:kernel-iteration-hypothesis}.

\begin{lemma}\label{lem:iterated-positive-bound}
Suppose that $u_0$ is nonzero. Let $\widehat c>0$ satisfy $I(\widehat c)<a$. For every $c\in(0,\widehat c)$, there are $\eta_0>0$ and $t_1>0$ such that
\begin{equation}\label{eq:positive-cone}
 u(t,x)\ge \eta_0
 \quad\text{for }t\ge t_1\text{ and }d(o,x)\le ct.
\end{equation}
\end{lemma}

\begin{proof}
Choose $a_0\in(0,a)$ with $I(\widehat c)<a_0$, and choose $\delta\in(0,1)$ as in \eqref{eq:small-reaction-lower}. Fix $R>0$, and write $V_R=\mu(B_R(o))$. By \eqref{eq:kernel-iteration-hypothesis}, there is $T>0$ such that
\begin{equation}\label{eq:one-step-amplification}
 e^{a_0T}V_R\inf_{0\le r\le\widehat cT+2R}q_T(r)\ge1.
\end{equation}
Indeed, choose $0<\gamma<a_0-I(\widehat c)$. For all sufficiently large $T$, \eqref{eq:kernel-iteration-hypothesis} bounds the left-hand side of \eqref{eq:one-step-amplification} from below by $V_R e^{(a_0-I(\widehat c)-\gamma)T}$, which tends to infinity as $T\to\infty$.

Fix $t_0>0$. By Lemma~\ref{lem:mild-comparison}, $u(t_0,\cdot)$ is continuous and strictly positive. Choose $0<\eta\leq\min\{\delta e^{-a_0T},\min_{\overline{B_R(o)}}u(t_0,\cdot)\}$. Then
\begin{equation}\label{eq:first-seed}
 \eta\le\delta e^{-a_0T},\qquad
 u(t_0,x)\ge\eta\quad\text{for }x\in B_R(o).
\end{equation}
Write $\mathbb N_0=\{0,1,2,\ldots\}$. We claim that
\begin{equation}\label{eq:discrete-plateau}
 u(t_0+kT,x)\ge\eta
 \quad\text{for }k\in\mathbb N_0\text{ and }x\in B_{k\widehat cT+R}(o).
\end{equation}
The case $k=0$ follows from \eqref{eq:first-seed}. Suppose \eqref{eq:discrete-plateau} holds for $k$, and fix $x\in B_{(k+1)\widehat cT+R}(o)$. Choose $y$ on the geodesic segment joining $o$ to $x$ so that
\[
 d(o,y)\le k\widehat cT,\qquad d(x,y)\le\widehat cT+R.
\]
For example, take $y=x$ if $d(o,x)\le k\widehat cT$, and otherwise choose $d(o,y)=k\widehat cT$. The triangle inequality then gives
\begin{equation}\label{eq:geodesic-ball-inclusions}
 B_R(y)\subset B_{k\widehat cT+R}(o),\qquad
 d(x,w)\le\widehat cT+2R\quad\text{for }w\in B_R(y).
\end{equation}
By the induction hypothesis, $u(t_0+kT,\cdot)\ge\eta\mathbf1_{B_R(y)}$. Comparing $u(t_0+kT+s,\cdot)$ with $z_y(s,\cdot)$ from Lemma~\ref{lem:small-linear-subsolution} for $0\leq s\leq T$, we obtain
\begin{align*}
 u(t_0+(k+1)T,x)
 &\ge\eta e^{a_0T}\int_{B_R(y)}q_T(d(x,w))\,d\mu(w)\\
 &\ge\eta e^{a_0T}V_R\inf_{0\le r\le\widehat cT+2R}q_T(r)
 \ge\eta,
\end{align*}
where the last two inequalities follow from \eqref{eq:geodesic-ball-inclusions} and \eqref{eq:one-step-amplification}. This proves \eqref{eq:discrete-plateau} for all $k\in\mathbb N_0$.

To pass from the times $t_0+kT$ to arbitrary times, define
\begin{equation}\label{eq:intermediate-mass}
 \kappa=\inf_{0\le s\le T}P_s\mathbf1_{B_R(o)}(o).
\end{equation}
For $s>0$, the function $s\mapsto P_s\mathbf1_{B_R(o)}(o)$ is strictly positive and continuous by integration of $q_s$ over the fixed ball. To check continuity at zero, choose $\psi\in C_c(B_R(o))$ with $0\leq\psi\leq1$ and $\psi(o)=1$. By continuity of $H_\tau\psi(o)$ at $\tau=0$, weak convergence of $\eta_s(\tau)\,d\tau$ to the point mass at zero, and positivity,
\[
 1\ge P_s\mathbf1_{B_R(o)}(o)\ge P_s\psi(o)\to1
 \quad\text{as }s\downarrow0.
\]
The minimum over $[0,T]$ in \eqref{eq:intermediate-mass} is therefore positive.

If $d(o,x)\le k\widehat cT$, then $B_R(x)\subset B_{k\widehat cT+R}(o)$. From \eqref{eq:linear-sandwich}, applied after time $t_0+kT$, and \eqref{eq:discrete-plateau}, we obtain
\[
 u(t_0+kT+s,x)\ge\eta P_s\mathbf1_{B_R(x)}(x)
 =\eta P_s\mathbf1_{B_R(o)}(o)\ge\eta\kappa
\]
for $0\leq s\leq T$, where the equality follows from isometry invariance. If $t=t_0+kT+s$ with $0\leq s<T$ and $(\widehat c-c)t\geq\widehat c(t_0+T)$, then $ct\leq\widehat c(t-t_0-T)\leq k\widehat cT$. This proves \eqref{eq:positive-cone} with $\eta_0=\eta\kappa$.
\end{proof}

\begin{lemma}\label{lem:saturation-in-cones}
Suppose $c_0,\eta_0,t_0>0$ satisfy $\eta_0\le1$ and
\begin{equation}\label{eq:saturation-assumption}
 u(t,x)\ge \eta_0\quad\text{for }t\ge t_0\text{ and }d(o,x)\le c_0t.
\end{equation}
Then, for every $c\in(0,c_0)$,
\begin{equation}\label{eq:saturation-conclusion}
 \lim_{t\to\infty}\sup_{d(o,x)\le ct}|u(t,x)-1|=0.
\end{equation}
\end{lemma}

\begin{proof}
Let $p:[0,\infty)\to[0,1]$ solve
\begin{equation}\label{eq:ode-saturation}
 p'(s)=f(p(s))\quad\text{for }s>0,\qquad p(0)=\eta_0.
\end{equation}
If $\eta_0<1$, \eqref{eq:nonlinear-f} implies that $p$ is increasing, and its limit must be a zero of $f$ in $[\eta_0,1]$. Thus $p(s)\to1$ as $s\to\infty$. The same conclusion holds for $\eta_0=1$, since then $p\equiv1$.

For $R>0$, let $v_R$ solve \eqref{eq:main-pde} with $v_R(0,\cdot)=\eta_0\mathbf1_{B_R(o)}$. Since $P_s1=1$, the function $(s,x)\mapsto p(s)$ solves \eqref{eq:mild-main} with initial value $\eta_0$. Comparison and \eqref{eq:mild-lipschitz} give
\begin{equation}\label{eq:finite-time-ode-approximation}
 0\le p(T)-v_R(T,o)
 \le \eta_0e^{MT}P_T\mathbf1_{\mathbb H^n\setminus B_R(o)}(o)
 \quad\text{for }T>0.
\end{equation}
For fixed $T>0$, $P_T\mathbf1_{\HH\setminus B_R(o)}(o)=\int_{r(y)\geq R}q_T(r(y))\,d\mu(y)\to0$ as $R\to\infty$, since $q_T(r(\cdot))$ has integral one.

Fix $\varepsilon\in(0,1)$. By \eqref{eq:ode-saturation}, choose $T>0$ such that $p(T)>1-\varepsilon/2$. By \eqref{eq:finite-time-ode-approximation}, there is $R>0$ such that
\begin{equation}\label{eq:ball-saturation}
 v_R(T,o)>1-\varepsilon.
\end{equation}
If $d(o,x)\le ct$, then
\[
 B_R(x)\subset B_{c_0(t-T)}(o)
 \quad\text{whenever }(c_0-c)t>c_0T+R.
\]
Assume also that $t-T\geq t_0$. Then \eqref{eq:saturation-assumption} gives $u(t-T,\cdot)\geq\eta_0\mathbf1_{B_R(x)}$. Let $\iota$ be an isometry with $\iota(x)=o$. Since $P_s$ commutes with $\iota$, the function $(s,y)\mapsto v_R(s,\iota(y))$ has initial value $\eta_0\mathbf1_{B_R(x)}$ and solves \eqref{eq:mild-main}. Comparison with $u(t-T+s,y)$ at $s=T$ and $y=x$ gives
\[
 u(t,x)\ge v_R(T,o)>1-\varepsilon
 \quad\text{for }d(o,x)\le ct
\]
for all sufficiently large $t$. Since $u\le1$, this proves \eqref{eq:saturation-conclusion}.
\end{proof}

\begin{proposition}
Assume\label{prop:nonlinear-lower-spreading} \eqref{eq:kpp}, $a>\Lambda$ and $0\leq u_0\leq1$ with $u_0$ nonzero. Let $c_*$ be given by \eqref{eq:speed-definition}. Then
\begin{equation}\label{eq:complete-inner-spreading}
 \lim_{t\to\infty}\sup_{d(o,x)\le ct}|u(t,x)-1|=0
 \quad\text{for every }c\in(0,c_*).
\end{equation}
\end{proposition}

\begin{proof}
Fix $0<c<c_*$ and choose $c<c_0<\widehat c<c_*$. By Lemma~\ref{hk:rate}, $I(\widehat c)<I(c_*)=a$. Applying Lemma~\ref{lem:iterated-positive-bound} with speeds $c_0$ and $\widehat c$ gives \eqref{eq:saturation-assumption} for some $\eta_0,t_0>0$. Lemma~\ref{lem:saturation-in-cones} at speed $c$ proves \eqref{eq:complete-inner-spreading}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:extinction}]
By \eqref{eq:linear-sandwich} and Lemma~\ref{lem:kernel-smoothing},
\[
 \|u(t,\cdot)\|_\infty\leq e^{at}\|P_tu_0\|_\infty
 \leq C_{11}\|u_0\|_p t^{-3/(2p)}e^{(a-\Lambda)t}
 \text{ for }t\geq1.
\]
This gives \eqref{eq:extinction-estimate} with $C_1=C_{11}$. For $a\leq\Lambda$, $e^{(a-\Lambda)t}\leq1$ and $t^{-3/(2p)}\to0$ as $t\to\infty$.
\end{proof}

\begin{lemma}\label{lem:strict-radial}
Suppose $u_0(x)=U_0(r(x))$, where $U_0:[0,\infty)\to[0,1]$ is nonincreasing, and $u_0$ is nonzero and compactly supported. Then $u(t,x)=U(t,r(x))$ for a function $U$ that is continuous and strictly decreasing in its second variable at each fixed $t>0$. Moreover, $U(t,r)\to0$ as $r\to\infty$ for every $t>0$.
\end{lemma}
\begin{proof}
Uniqueness and invariance under isometries fixing $o$ give radial symmetry, and Lemma~\ref{lem:mild-comparison} gives continuity. Let $\Sigma$ be a totally geodesic hyperplane with $o\notin\Sigma$. Denote reflection across $\Sigma$ by $\sigma$, and let $D$ be the component of $\HH\setminus\Sigma$ containing $o$. Let $H_s^D$ denote the heat semigroup for $\partial_s w=\Delta_g w$ in $D$ with zero boundary values on $\Sigma$. Reflection gives
\begin{equation}\label{eq:reflection-heat}
 H_s^D\varphi(x)=\int_D[h_s(d(x,y))-h_s(d(x,\sigma y))]\varphi(y)\,d\mu(y)
 \text{ for }s>0,\ x\in D.
\end{equation}
To verify \eqref{eq:reflection-heat}, extend $\varphi\in C_c(D)$ antisymmetrically to $\HH$. Its full heat evolution vanishes on $\Sigma$ and has initial value $\varphi$ in $D$. Applying the comparison argument following \eqref{eq:heat-conservation} on $D\cap B_R$ gives uniqueness for the bounded Dirichlet problem. This proves \eqref{eq:reflection-heat} on $C_c(D)$ and hence for bounded measurable $\varphi$ by equality of the kernel measures. The Dirichlet heat kernel is strictly positive in the connected domain $D$, by the strong maximum principle.

Define $K_t\varphi=\int_0^\infty H_s^D\varphi\,\eta_t(s)\,ds$ for $t>0$. By \eqref{hk:subordination} and \eqref{eq:reflection-heat}, its kernel is
\begin{equation}\label{eq:reflection-fractional}
 q_t(d(x,y))-q_t(d(x,\sigma y))\text{ for }x,y\in D.
\end{equation}
Since the Dirichlet heat kernel and $\eta_t$ are strictly positive, the difference in \eqref{eq:reflection-fractional} is positive for all $x,y\in D$. If $\widetilde\varphi$ is the antisymmetric extension of a bounded measurable $\varphi$ on $D$, then $(P_t\widetilde\varphi)|_D=K_t\varphi$. The function $P_t\widetilde\varphi$ is again antisymmetric because $P_t$ commutes with $\sigma$. Hence $K_tK_s=K_{t+s}$ for $s,t>0$, and $\|K_t\varphi\|_\infty\leq\|\varphi\|_\infty$.

Set $w(t,x)=u(t,x)-u(t,\sigma x)$. Define $d_f(t,x)$ to be the quotient
$[f(u(t,x))-f(u(t,\sigma x))]/w(t,x)$ where $w(t,x)\ne0$, and set it to zero where $w(t,x)=0$. Then $d_f(t,\sigma x)=d_f(t,x)$ and $|d_f|\leq M$, where $M=\max_{[0,1]}|f'|$. Since $(d_f+M)w$ is antisymmetric, subtracting \eqref{eq:shifted-mild} at $\sigma x$ from the same identity at $x$ and restricting to $D$ gives
\begin{equation}\label{eq:reflection-difference}
 \begin{split}
 w(t,\cdot)&=e^{-Mt}K_tw(0,\cdot)\\
 &\quad+\int_0^te^{-M(t-s)}K_{t-s}
 [(d_f(s,\cdot)+M)w(s,\cdot)]\,ds\text{ on }D.
 \end{split}
\end{equation}
The coefficient $d_f+M$ is nonnegative. Iterating \eqref{eq:reflection-difference} preserves positivity, and the remainder after $N$ iterations has norm at most $(2Mt)^N/N!$, since $|w|\leq1$. Thus $w(0,\cdot)\geq0$ implies
\begin{equation}\label{eq:reflection-positive}
 w(t,x)\geq e^{-Mt}K_tw(0,\cdot)(x)\text{ for }t>0,\ x\in D.
\end{equation}

For $x\in D$, reflection geometry gives $r(x)<r(\sigma x)$, so $w(0,x)\geq0$. We show that $\{x\in D:w(0,x)>0\}$ has positive measure. Use a nonincreasing representative of $U_0$, and put $R=\sup\{r\geq0:U_0(r)>0\}$. The assumptions give $0<R<\infty$. Set $\ell=d(o,\Sigma)>0$, and choose $r_0$ with $\max\{0,R-2\ell\}<r_0<R$. On the normal geodesic through $o$, take $x_0$ at distance $r_0$ from $o$ in the direction away from $\Sigma$. Then $r(x_0)=r_0<R$ and $r(\sigma x_0)=r_0+2\ell>R$. These strict inequalities persist near $x_0$. Choose $r_1$ with $r_0<r_1<R$ and shrink this neighborhood so that $r(x)<r_1$ there. Monotonicity gives $u_0(x)\geq U_0(r_1)>0$, whereas $u_0(\sigma x)=0$. Hence $w(0,\cdot)$ is positive on a set of positive measure. Integrating $w(0,\cdot)$ against the positive kernel in \eqref{eq:reflection-fractional} gives $K_tw(0,\cdot)(x)>0$. By \eqref{eq:reflection-positive}, $u(t,x)>u(t,\sigma x)$ for $x\in D$ and $t>0$.

Fix $0\leq s_1<s_2$ and a geodesic ray from $o$. The hyperplane perpendicular to the ray at distance $(s_1+s_2)/2$ reflects its point at distance $s_1$ to its point at distance $s_2$. The preceding strict comparison therefore gives $U(t,s_1)>U(t,s_2)$. For $0<\beta<2\rho$ we have $u_0\leq(\cosh R)^\beta W_\beta$. By \eqref{eq:linear-sandwich} and \eqref{hk:weight-bound}, $U(t,r)\leq e^{(a-\kappa_\beta^\alpha)t}(\cosh R/\cosh r)^\beta$, which tends to zero as $r\to\infty$ for each fixed $t>0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:spreading}]
By the support condition, $u_0\leq(\cosh R_0)^{\beta_*}W_{\beta_*}$. Since $a-\kappa_{\beta_*}^\alpha=\beta_*c_*$ by \eqref{eq:speed-variational}, estimates \eqref{eq:linear-sandwich} and \eqref{hk:weight-bound} yield
\[
 \sup_{r(x)\geq ct}u(t,x)\leq (2\cosh R_0)^{\beta_*}e^{-\beta_*(c-c_*)t}
 \quad\text{for }t>0,\ c>c_*.
\]
This proves \eqref{eq:outer-spreading}. Proposition~\ref{prop:nonlinear-lower-spreading} gives \eqref{eq:inner-spreading}. Fix $\theta\in(0,1)$ and $\varepsilon\in(0,c_*)$. These estimates imply, for all sufficiently large $t$,
\[
 u(t,x)>\theta\text{ if }r(x)\leq(c_*-\varepsilon)t,
 \qquad
 u(t,x)<\theta\text{ if }r(x)\geq(c_*+\varepsilon)t.
\]
These inequalities imply \eqref{eq:level-inclusions}. Continuity on each geodesic ray from $o$ gives a point of $\Gamma_\theta(t)$ on the ray. Moreover, $|r(x)/t-c_*|<\varepsilon$ for every $x\in\Gamma_\theta(t)$ at all such times. Letting $\varepsilon\downarrow0$ proves \eqref{eq:level-radius-limit}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:level-volume}]
By \eqref{eq:polar-geometry}, the volume of a ball is
\[
 \mu(B_R)=\omega_{n-1}\int_0^R(\sinh s)^{2\rho}\,ds,
\]
where $\omega_{n-1}$ is the surface area of the unit sphere. For $R\geq2$, integration over $[R-1,R]$ gives a lower bound by a positive multiple of $e^{2\rho R}$. The estimate $\sinh s\leq e^s/2$ gives the corresponding upper bound. Thus
\[
 \log\mu(B_R)=2\rho R+O(1)\text{ as }R\to\infty.
\]
For fixed $\varepsilon\in(0,c_*)$, \eqref{eq:level-inclusions} implies
\[
 \mu(B_{(c_*-\varepsilon)t})\leq\mu(E_\theta(t))
 \leq\mu(B_{(c_*+\varepsilon)t})\text{ for all sufficiently large }t.
\]
Taking logarithms and dividing by $t$, we obtain a lower limit of at least $2\rho(c_*-\varepsilon)$ and an upper limit of at most $2\rho(c_*+\varepsilon)$ as $t\to\infty$. Letting $\varepsilon\downarrow0$ gives \eqref{eq:level-volume}.
\end{proof}

\section{The logarithmic correction}\label{sec:log}

Assume the hypotheses of Theorem~\ref{thm:spreading}. We first prove the lower inclusion under the integral condition in \eqref{eq:logmoment}. We then prove the upper inclusion under \eqref{eq:kpp} and establish necessity of the integral condition.
\subsection{Diffusion in a Busemann coordinate}
To estimate the probability of reaching a ball, we first follow the displacement normal to a family of horospheres. We then estimate the displacement along the horospheres.
Let $m=n-1$ and write $x=(x',y)$ with $x'=(x_1,\ldots,x_m)\in\RR^m$ and $y>0$.
In the upper half-space model, $g=y^{-2}(\sum_{i=1}^m dx_i^2+dy^2)$ and $|g|^{1/2}=y^{-n}$.
Substitution in \eqref{eq:laplace-coordinate-definition} gives
\begin{equation}\label{eq:upper-half-laplacian}
 \Delta_g\varphi
 =y^2\left(\sum_{i=1}^m\partial_{x_i}^2\varphi+\partial_y^2\varphi\right)
 -(n-2)y\partial_y\varphi
 \quad\text{for }\varphi\in C^2(\HH).
\end{equation}
Set $b(x',y)=-\log y$. Since $\partial_y b=-1/y$ and $\partial_y^2 b=1/y^2$, we obtain
\begin{equation}\label{eq:busemann-differential}
 |\nabla_g b|_g^2=y^2(\partial_y b)^2=1,\qquad
 \Delta_g b=1+(n-2)=m\quad\text{on }\HH.
\end{equation}
Let $(S_t)_{t\geq0}$ be an $\alpha$-stable subordinator with $S_0=0$ and density $\eta_t$ at time $t>0$, as in \eqref{hk:laplace}.
Let $(\mathcal B_s)_{s\geq0}$ be a standard real Brownian motion, independent
of $(S_t)_{t\geq0}$, and set
\begin{equation}\label{eq:horo-random-variable}
 Y_t=mS_t+\sqrt2\mathcal B_{S_t}\quad\text{for }t\geq0.
\end{equation}
For bounded Borel functions $G:\mathbb R\to\mathbb R$, define
\begin{equation}\label{eq:horo-semigroup}
 (Q_tG)(z)=\mathbb E G(z+Y_t)
 \quad\text{for }z\in\mathbb R\text{ and }t\geq0.
\end{equation}

For a Borel function $F_0:\RR\to[0,1]$, let $U_b$ solve \eqref{eq:main-pde} with initial value $F_0\circ b$. Set $F(t,z)=U_b(t,(0,e^{-z}))$ for $t>0$, $z\in\RR$, and $F(0,z)=F_0(z)$. By uniqueness and invariance under horizontal translations, $U_b(t,x)=F(t,b(x))$ for $t>0$.
\begin{lemma}\label{lem:horo-reduction}
For every bounded Borel function $G:\RR\to\RR$, the heat semigroup $H_s$ and its subordinate semigroup $P_t$ satisfy
\begin{equation}\label{eq:horo-heat-reduction}
 H_s(G\circ b)(x)
 =\mathbb E G\bigl(b(x)+ms+\sqrt2\mathcal B_s\bigr)
 \quad\text{for }s>0\text{ and }x\in\mathbb H^n,
\end{equation}
and
\begin{equation}\label{eq:horo-fractional-reduction}
 P_t(G\circ b)(x)=(Q_tG)(b(x))
 \quad\text{for }t>0\text{ and }x\in\mathbb H^n.
\end{equation}
The function $F$ is the unique mild solution with values in $[0,1]$ of
\begin{equation}\label{eq:horo-mild}
 F(t,\cdot)=Q_tF_0+
 \int_0^tQ_{t-s}\bigl(f(F(s,\cdot))\bigr)\,ds
 \quad\text{for }t\geq0.
\end{equation}
For $t>0$, $F(t,\cdot)$ is continuous and is nonincreasing whenever $F_0$ is nonincreasing.
\end{lemma}

\begin{proof}
By the chain rule and \eqref{eq:busemann-differential},
\[
 \Delta_g(G\circ b)
 =(G''\circ b)|\nabla_g b|_g^2+(G'\circ b)\Delta_g b
 =(G''+mG')\circ b
 \quad\text{for }G\in C^2(\RR).
\]
For $G\in C_c^\infty(\RR)$, the function
$w(s,z)=\mathbb E G(z+ms+\sqrt2 \mathcal B_s)$ solves
$\partial_s w=\partial_z^2 w+m\partial_z w$ with $w(0,z)=G(z)$.
It follows that $w(s,b(x))$ solves the heat equation on $\HH$ with initial value $G\circ b$.
The uniqueness argument following \eqref{eq:heat-conservation} gives \eqref{eq:horo-heat-reduction} for these $G$.
For fixed $s>0$ and $x\in\HH$, both sides integrate $G$ against probability measures on $\RR$.
Since $C_c^\infty(\RR)$ determines these measures, the identity holds for every bounded Borel $G$.
Integrating \eqref{eq:horo-heat-reduction} against $\eta_t(s)\,ds$ gives \eqref{eq:horo-fractional-reduction} by \eqref{eq:bounded-semigroup-definition} and the definitions of $Y_t$ and $Q_t$ in \eqref{eq:horo-random-variable}--\eqref{eq:horo-semigroup}, since $\mathcal B$ and $S$ are independent.

Since $b(\HH)=\RR$, \eqref{eq:horo-fractional-reduction} and $P_{t+s}=P_tP_s$ give $Q_{t+s}=Q_tQ_s$. Substituting $U_b(t,x)=F(t,b(x))$ into \eqref{eq:mild-main} gives \eqref{eq:horo-mild}. Conversely, any solution of \eqref{eq:horo-mild} with values in $[0,1]$ gives a solution of \eqref{eq:mild-main} by composition with $b$. Thus Lemma~\ref{lem:mild-comparison} gives uniqueness, comparison, and the bound $0\leq F\leq1$. In particular, \eqref{eq:mild-lipschitz} holds on $\RR$ for any two solutions with initial values in $[0,1]$, with $Q_t$ in place of $P_t$.

Continuity follows from Lemma~\ref{lem:mild-comparison} applied to $U_b$. If $F_0$ is nonincreasing, comparison with the translate $F_0(\cdot+h)$ gives $F(t,z+h)\leq F(t,z)$ for $h>0$, since $Q_t$ commutes with translations.
\end{proof}

\subsection{Transition probabilities in a half-line}

Take $o=(0,1)$ in the upper half-space model and put $x_r=(0,e^{-r})$ for $r\in\RR$. Thus $b(x_r)=r$ and $d(o,x_r)=|r|$. Let $(\Xi,e^{-B})$ have law $q_1(r(x))\,d\mu(x)$, where $\Xi\in\RR^m$ and $B\in\RR$. Horizontal translations and dilations are isometries. Hence one step of $P_1$ from $(x',e^{-z})$ has endpoint
\begin{equation}\label{br:step}
 (x'+e^{-z}\Xi,e^{-z-B})\quad\text{for }x'\in\RR^m,\ z\in\RR.
\end{equation}
We use independent copies of this pair for successive steps. In particular $B$ has the law of $Y_1$ in \eqref{eq:horo-random-variable}. Put $J(\gamma)=[\gamma(2\rho-\gamma)]^\alpha$ for $0<\gamma<2\rho$. By conditioning on $S_s$ in \eqref{eq:horo-random-variable}, we obtain
\begin{equation}\label{br:lap}
 \mathbb E e^{-\gamma Y_s}=e^{-sJ(\gamma)}
 \quad\text{for }s\geq0,\quad 0<\gamma<2\rho.
\end{equation}
For one step define $d\mathbb P_\gamma=e^{-\gamma B+J(\gamma)}\,d\mathbb P$. Use the product of these laws for several steps, with expectation $\mathbb E_\gamma$.
By differentiation in \eqref{br:lap}, $\mathbb E_\gamma B=J'(\gamma)$.
For $v>0$ and $\gamma=I'(v)$, Lemma~\ref{hk:rate} gives
\begin{equation}\label{br:tilt}
 I(v)=\gamma v+J(\gamma),\qquad J'(\gamma)=-v.
\end{equation}
Thus $X=B+v$ has mean zero under $\mathbb P_\gamma$. In fact, by \eqref{br:lap},
\[
 \log\mathbb E_\gamma e^{\lambda X}
 =\lambda v+J(\gamma)-J(\gamma-\lambda)
 \quad\text{for }\gamma-2\rho<\lambda<\gamma.
\] We take $c_*/2\leq v\leq c_*$ and write $\gamma_- = I'(c_*/2)$, $\gamma_+=\beta_*$. Since $[\gamma_-,\gamma_+]$ lies in $(\rho,2\rho)$, the last formula gives a common open interval of exponential moments about zero. Moreover $\operatorname{Var}_\gamma X=-J''(\gamma)$ is bounded above and bounded away from zero, by the strict inequality for $j''$ in the proof of Lemma~\ref{hk:rate}. All bounds for these walks are uniform in $v$. The constants in this section may depend on $n,\alpha,a$ and on $f$. Constants in the final level estimates may also depend on the datum and the indicated levels. Numbered constants in a proof are local to that proof unless identified explicitly.

\begin{lemma}\label{br:increment}
The density of $B$ under $\mathbb P_\gamma$ is comparable to
\begin{equation}\label{br:density}
 (1+|z|)^{-1-\alpha}\exp((\rho-\gamma)z-\rho|z|)
 \quad\text{for } z\in\RR.
\end{equation}
For some $p\in(0,1)$, $\sup_{\gamma_-\leq\gamma\leq\gamma_+}\mathbb E_\gamma|\Xi|^p<\infty$.
\end{lemma}
\begin{proof}
If $B=z$ and $\xi=e^{z/2}\Xi$, the distance $d$ from $o$ satisfies
$\cosh d=\cosh z+|\xi|^2/2$, and $d\mu=e^{\rho z}\,d\xi\,dz$.
By \eqref{eq:fixed-time-tail} and positivity on compact sets,
$q_1(d)\asymp(1+d)^{-1-\alpha}(\cosh d)^{-2\rho}$.
Substituting $\xi=(\cosh z)^{1/2}\zeta$ and using $d\geq|z|$ gives the upper bound in \eqref{br:density}, since $m=2\rho$ and $(1+|\zeta|^2/2)^{-2\rho}$ is integrable on $\RR^m$. On $|\zeta|\leq1$, $d\leq|z|+C_1$, which gives the lower bound. Inserting $|\Xi|^p$ adds the factor
$e^{-pz/2}(\cosh z)^{p/2}|\zeta|^p$. Both integrals remain finite uniformly if $0<p<\min(1,2\rho-\gamma_+)$.
\end{proof}

All time indices of the walk are integers. Write $B_i$ for the vertical increments in successive copies of \eqref{br:step} and put $X_i=B_i+v$. Under $\mathbb P_\gamma$ the $X_i$ are independent copies of $X$. Set $T_0=0$, $T_k=\sum_{i=1}^k X_i$ for $k\geq1$. For $x,y\geq0$ let $p_k^+(x,y)$ denote the density at $y$ of $x+T_k$ restricted to paths with $x+T_i\geq0$ for $1\leq i\leq k$. To specify its values also at $y=0$, let $p_X$ be the continuous density of $X$ under $\mathbb P_\gamma$. Continuity follows from the Gaussian mixture for $B$ and the finite negative moment $\mathbb E S_1^{-1/2}$. Use $p_1^+(x,y)=p_X(y-x)$ and
\[
 p_{k+1}^+(x,y)=\int_0^\infty p_k^+(x,z)p_X(y-z)\,dz
 \quad\text{for }x,y\geq0,\ k\geq1.
\] We use the following estimates also for the walk with increments $-X_i$. We include the proof to track the uniformity in the change of measure. The use of a logarithmic boundary in estimating first crossings follows the random walk argument of Mallein \cite{Mallein}.

\begin{lemma}\label{br:ballot}
For every fixed $L\geq0$ there are $C_1,C_2,C_3,C_4>0$ such that
\begin{align}
 \mathbb P_\gamma(x+T_i+L\log(1+i)\geq0,\ 1\leq i\leq k)
 &\leq C_1(1+x)(1+k)^{-1/2},\label{br:surv}\\
 p_k^+(x,y)&\leq C_2\frac{(1+x)(1+y)}{(1+k)^{3/2}}
 e^{-C_3|x-y|/\sqrt{1+k}},\label{br:kill}\\
 \int_1^2p_k^+(1,y)\,dy&\geq C_4(1+k)^{-3/2}\label{br:cyc}
\end{align}
for $x,y\geq0$ and integers $k\geq1$.
\end{lemma}
\begin{proof}
We first record two uniform estimates for either sign of the increments. In this proof let $Z$ denote the chosen signed increment. We also allow its law to be multiplied by $e^{\lambda Z}/M_Z(\lambda)$, where $M_Z(\lambda)=\mathbb E_\gamma e^{\lambda Z}$ and $|\lambda|$ is sufficiently small. We denote the resulting product law and expectation by $\mathbb P_{\gamma,\lambda}$ and $\mathbb E_{\gamma,\lambda}$. By \eqref{br:density} these densities are bounded, have a common exponential majorant and have variances bounded away from zero. In addition,
\begin{equation}\label{br:over}
 \mathbb E_{\gamma,\lambda}[-h-Z\mid Z<-h]\leq C_5
 \quad\text{for } h\geq0.
\end{equation}
Indeed, the ratio of the probabilities of $Z<-h-u$ and $Z<-h$ is bounded by $C_6e^{-C_7u}$ for $u\geq0$, by integration of \eqref{br:density} with the additional exponential factor.

The sum of $k$ increments has density bounded by $C_8/\sqrt k$. To see this, let $\phi$ be the characteristic function of one increment. The densities form a compact family in $L^1\cap L^2$ by \eqref{br:density}, continuity of translations and dominated convergence. Uniform third moments and the variance bound give $|\phi(\xi)|\leq e^{-C_9\xi^2}$ for $|\xi|\leq d_0$ with $d_0>0$. On $|\xi|\geq d_0$, compactness and the Riemann--Lebesgue lemma give a uniform bound strictly below one, since the laws have densities. Plancherel's identity bounds $\int|\phi|^2$ uniformly. Fourier inversion applied to $\phi^k$ proves the assertion for $k\geq2$, and the one-step bound covers $k=1$. When $\lambda=0$ and the variance is $\sigma^2$, the same estimates give
\begin{equation}\label{br:local}
 \sqrt k\,\mathbb P_\gamma(0\leq T_k\leq1)
 =(2\pi\sigma^2)^{-1/2}+o(1)\quad\text{as }k\to\infty .
\end{equation}
Indeed, after the substitution $\xi=u/\sqrt k$ the expansion
$\phi(u/\sqrt k)^k=\exp(-\sigma^2u^2/2)+o(1)$ is uniform on bounded $u$-intervals. The preceding bounds control the remaining integral uniformly, also for evaluation points in $[0,1]$.

Let $Z_i$ be independent copies of $Z$ and let $\mathcal F_i=\sigma(Z_1,\ldots,Z_i)$, with $\mathcal F_0$ trivial. Write $V_i=x+\sum_{j=1}^i Z_j+L\log(1+i)$, $V_0=x$, and $\tau=\inf\{i\geq1:V_i<0\}$. Put $p_i=\mathbb P_{\gamma,\lambda}(\tau>i)$, $d_i=L\log(1+1/i)$ and $\mu_\lambda=\mathbb E_{\gamma,\lambda} Z$. The process $\sum_{j=1}^i(Z_j-\mu_\lambda)$ is an integrable martingale for $(\mathcal F_i)$. Stopping it at the bounded time $\tau\wedge k$ gives
\[
 \mathbb E_{\gamma,\lambda}V_{\tau\wedge k}
 =x+\sum_{i=1}^k(d_i+\mu_\lambda)p_{i-1}
 \quad\text{for }k\geq1.
\]
On $\{\tau\geq i\}$ the height $h_i=V_{i-1}+d_i$ is nonnegative and $\mathcal F_{i-1}$-measurable. Conditional on $\mathcal F_{i-1}$, a crossing at $i$ amounts to $Z_i<-h_i$. By \eqref{br:over},
$\mathbb E_{\gamma,\lambda}[-V_i\mathbf1_{\{\tau=i\}}]\leq C_5\mathbb P_{\gamma,\lambda}(\tau=i)$.
Summing over $i\leq k$ gives
\[
 \mathbb E_{\gamma,\lambda}[V_k\mathbf1_{\{\tau>k\}}]\leq
 H_k:=1+C_5+x+\sum_{i=1}^k(d_i+|\mu_\lambda|)p_{i-1}.
\]
For $V_k\geq h\sqrt k$ use this expectation, and for $0\leq V_k<h\sqrt k$ condition at $\lfloor k/2\rfloor$ and apply the density bound. Thus
\[
 p_k\leq H_k/(h\sqrt k)+C_{10}h\,p_{\lfloor k/2\rfloor}
 \quad\text{for } k\geq1,\ h>0.
\]
Choosing $h$ so that $\sqrt2 C_{10}h<1/2$ and using $H_i\leq H_k$ for $i\leq k$ proves $p_k\leq C_{11}H_k/\sqrt{1+k}$ by induction. Consequently
\[
 H_k\leq H_0\exp\left(C_{11}\sum_{i=1}^k
 (d_i+|\mu_\lambda|)/\sqrt i\right).
\]
Since $d_i\leq L/i$ and $|\mu_\lambda|\leq C_{12}|\lambda|$, this proves \eqref{br:surv} and gives the same bound for any number of steps up to $k$ when $|\lambda|\leq d_1/\sqrt k$, with $d_1>0$ fixed and small.

Set $b_0=\lfloor k/3\rfloor$ and split the $k$ increments into three blocks of lengths $b_0,k-2b_0,b_0$. For the law of $Z$ tilted by $\lambda$, write $s_j^+(x)$ for the probability of staying nonnegative for $j$ steps starting at $x$ and $s_j^-(y)$ for the corresponding probability starting at $y$ with the increments negated. Both probabilities are one for $j=0$. Reversing the last block replaces the increment density $p_\lambda(u)$ by $p_\lambda(-u)$, the density for $-Z$ tilted by $-\lambda$. Thus the preceding survival estimate with $L=0$ applies to both blocks. Integrating over their endpoints and omitting the restriction in the middle bounds the density under the additional tilt by
\[
 s_{b_0}^+(x)\frac{C_8}{\sqrt{k-2b_0}}s_{b_0}^-(y)
 \leq C_{14}\frac{(1+x)(1+y)}{(1+k)^{3/2}}
 \quad\text{for }|\lambda|\leq d_1/\sqrt k .
\] Returning to the original law multiplies the density by $M_Z(\lambda)^k e^{-\lambda(y-x)}$. Since $\log M_Z(\lambda)\leq C_{13}\lambda^2$, the choice $\lambda=d_1\operatorname{sgn}(y-x)/\sqrt k$ proves \eqref{br:kill}.

Finally, for increments with sum in $[0,1]$, cyclically starting after a minimum of the partial sums at indices $0,\ldots,k-1$ gives nonnegative partial sums. By invariance under cyclic permutations the desired probability is at least $k^{-1}\mathbb P_\gamma(0\leq T_k\leq1)$. Apply \eqref{br:local} for large $k$ and positivity and compactness for the remaining $k$.
\end{proof}

\subsection{A lower estimate at a prescribed time}

Write $\ell=3/(2\beta_*)$. Fix a large integer $N$ and set
\begin{equation}\label{br:scales}
 v=\frac{R_*(N)}N,\quad \gamma=I'(v),\quad D=a-I(v),\quad
 A_i=\frac{e^{Di}}{(1+i)^{3/2}}\quad\text{for }0\leq i\leq N.
\end{equation}
Here $A_i$ are positive numbers, and $A$ without a subscript is the diffusion operator. Since $R_*(t)=c_*t-\ell\log(1+t)$, Taylor's formula at $c_*$ gives
\[
 DN=\tfrac32\log(1+N)+O(N^{-1}\log^2(1+N)).
\]
Thus $D>0$, $c_*/2\leq v<c_*$ for large $N$, and $A_N\asymp1$. Convexity of $s\mapsto Ds-\tfrac32\log(1+s)$ on $[0,N]$ and its endpoint values yield $A_i\leq C_1$. Since $A_i\geq(1+i)^{-3/2}$ and $A_{N-i}\geq A_N e^{-Di}$, the same upper bound on $A_i$ gives
\begin{equation}\label{br:Ai}
 C_2(1+\min(i,N-i))^{-3/2}\leq A_i\leq C_1
 \quad\text{for }0\leq i\leq N .
\end{equation}

Let $\Pi_i$ denote multiplication by $\mathbf1_{\{b\geq vi\}}$ and put
$\mathcal K_{i,i}=\mathrm{Id}$,
$\mathcal K_{i,j}=\Pi_i e^aP_1\mathcal K_{i-1,j}$ for $0\leq j<i\leq N$.
Starting at time index $i$ and applying \eqref{br:step} backwards through $k$ steps, denote the successive positions by $Z_i,\ldots,Z_{i-k}$. Write $z_j=b(Z_j)-vj$. If $z_i=x$, then $z_{i-k}=x+T_k$ under the tilt. By \eqref{br:tilt}, the change of law on these $k$ steps is
\begin{equation}\label{br:path}
 e^{ak}\,d\mathbb P
 =e^{Dk+\gamma(z_{i-k}-x)}\,d\mathbb P_\gamma .
\end{equation}
In particular, for $x\geq0$ and $j<i$, on inserting $\Pi_j$ at the initial index $j$, the density in $z_j$ uses $p_{i-j}^+(x,\cdot)$.

For $L>0$ define $D_L=\{(x',y):1\leq b(x',y)\leq2,\ |x'|\leq L\}$ and set $\lambda_i=\mathcal K_{i,0}\mathbf1_{D_L}$ for $0\leq i\leq N$.

\begin{lemma}\label{br:seed}
There are fixed $L,K_0,C_1>0$ such that, for all sufficiently large $N$,
\begin{equation}\label{br:seedest}
 0\leq\lambda_i\leq K_0 A_i\quad\text{for }0\leq i\leq N,
 \qquad \lambda_N(x_{vN+1})\geq C_1 .
\end{equation}
\end{lemma}
\begin{proof}
For $x=b(Z_i)-vi\geq0$ and $i\geq1$, \eqref{br:path} and \eqref{br:kill} give
\[
 \lambda_i(Z_i)\leq e^{Di-\gamma x}\int_1^2 e^{\gamma y}p_i^+(x,y)\,dy
 \leq C_2 A_i(1+x)e^{-\gamma x}.
\]
This proves the upper bound with $K_0\geq1$ independent of $L$.

Start now at $Z_N=x_{vN+1}$, and let $E$ be the event that $z_j\geq0$ for $0\leq j\leq N$ and $1\leq z_0\leq2$. By \eqref{br:cyc}, $\mathbb P_\gamma(E)\geq C_3(1+N)^{-3/2}$. Write $Z'_j$ for the horizontal coordinate of $Z_j$. In the order of the steps from $N$ down to zero, let $(\Xi_i,B_i)$ be the independent copies of the pair in \eqref{br:step}. Since $Z'_N=0$, we have
\[
 Z'_{j-1}-Z'_j=e^{-vj-z_j}\Xi_{N-j+1}
 \quad\text{for }1\leq j\leq N .
\]
For $p$ as in Lemma~\ref{br:increment}, subadditivity of the $p$th power gives
\[
 \mathbb E_\gamma[|Z'_0|^p\mathbf1_E]\leq
 \sum_{j=1}^N e^{-pvj}\mathbb E_\gamma[e^{-pz_j}|\Xi_{N-j+1}|^p\mathbf1_E].
\]
For $j\leq N/2$ keep only the restrictions down to and including $z_j$. These restrictions depend only on the first $N-j$ pairs and are independent of $\Xi_{N-j+1}$. Thus \eqref{br:kill} bounds the expectation in the sum by
\[
 \mathbb E_\gamma|\Xi|^p\int_0^\infty e^{-py}p_{N-j}^+(1,y)\,dy
 \leq C_4(1+N)^{-3/2}.
\]
For $j>N/2$ use $e^{-pz_j}\leq1$ on $E$ and sum the geometric tail. Thus the entire sum is at most $C_5(1+N)^{-3/2}$. Choose $L$ with $C_5L^{-p}<C_3/2$. By Markov's inequality and \eqref{br:path},
$\lambda_N(x_{vN+1})\geq (C_3/2)e^{DN}(1+N)^{-3/2}$. The lower bound follows from $A_N\asymp1$.
\end{proof}

Fix $L$ and $K_0\geq1$ as in Lemma~\ref{br:seed} and choose $R>0$ with $D_L\subset B_R$. Write $\mathcal S_s g$ for the solution of \eqref{eq:main-pde} at time $s$ from $g$, where $0\leq g\leq1$. For $\varepsilon>0$ small define
\begin{equation}\label{br:caps}
 w_0=\varepsilon\mathbf1_{B_R},\qquad
 w_i=\min\{K_0\varepsilon A_i,\mathcal S_1 w_{i-1}\}
 \quad\text{for }1\leq i\leq N .
\end{equation}
Put $w(i+s)=\mathcal S_s w_i$ for $0\leq i<N$, $0\leq s<1$, and $w(N)=w_N$. By the positive-time continuity proved in Lemma~\ref{lem:mild-comparison}, the left limit is $w(i-)=\mathcal S_1w_{i-1}$ for $1\leq i\leq N$. By comparison, $w(t)\leq\mathcal S_t w_0$. The reflection argument in \eqref{eq:reflection-positive} preserves radial monotonicity for every radial nonincreasing datum with values in $[0,1]$. Taking a minimum with a constant also preserves this property. We therefore write $w(t,r)$ for the radial values. From \eqref{eq:linear-sandwich}, \eqref{br:caps} and $A_{i-1}/A_i\leq 2^{3/2}$,
\begin{equation}\label{br:global}
 0\leq w(t,r)\leq C_3\varepsilon A_{\lfloor t\rfloor}
 \quad\text{for }0\leq t\leq N,\ r\geq0.
\end{equation}
This holds for $w(i-)$ as well. We always take $\varepsilon$ small enough that the upper bound is less than one.

\begin{lemma}\label{br:capupper}
There are $C_4,d_2,Z>0$ independent of $N,\varepsilon$ such that, with $i=\lfloor t\rfloor$ and $z=r-vt$,
\begin{equation}\label{br:profile}
 w(t,r)\leq C_4\varepsilon A_i(1+z)e^{-\gamma z-d_2z/\sqrt{1+i}}
 \quad\text{for }0\leq t\leq N,\ z\geq0.
\end{equation}
The same estimate holds just before each truncation. In particular $w(i-)-w_i$ is supported in $\overline B_{vi+Z}$ for $1\leq i\leq N$.
\end{lemma}
\begin{proof}
The estimate at time zero follows from the support of $w_0$. At time $i\geq1$ start from $x_r$ with $x=r-vi\geq0$. Iterate the upper inequality in \eqref{eq:linear-sandwich} backwards, stopping at the first index $i-k$ for which $z_{i-k}<0$, or at zero if there is no crossing. On a first crossing at step $k$ use $w_{i-k}\leq K_0\varepsilon A_{i-k}$. By \eqref{br:path} the contribution is bounded by
\[
 K_0\varepsilon A_{i-k}e^{Dk-\gamma x}
 \mathbb P_\gamma(x+T_j\geq0\ (0\leq j<k),\ x+T_k<0).
\]
For $k\geq2$ integrate $p_{k-1}^+(x,y)$ against $\mathbb P_\gamma(X<-y)$ over $y\geq0$. In view of \eqref{br:kill} and the exponential tail in \eqref{br:density}, this probability is at most
$C_5(1+x)(1+k)^{-3/2}e^{-d_3 x/\sqrt{1+k}}$ for a sufficiently small $d_3>0$. The tail estimate gives the same bound for $k=1$. On paths with no crossing we have $0\leq z_0\leq R$ whenever $w_0(Z_0)>0$, so \eqref{br:kill} gives the same estimate with $k=i$ and a constant depending on $R$. Summing and using
\begin{equation}\label{br:convolution}
 \sum_{k=0}^i(1+k)^{-3/2}(1+i-k)^{-3/2}
 \leq C_6(1+i)^{-3/2}\quad\text{for }i\geq0
\end{equation}
proves \eqref{br:profile} at integer times, including the values before truncation. Inequality \eqref{br:convolution} follows by splitting at $i/2$.

At an integer $i$ the argument starts with $w(i-)=\mathcal S_1w_{i-1}$, so the same bound holds before taking the minimum in \eqref{br:caps}. For $t=i+s$, $0<s<1$, use $w(t)\leq e^{as}P_s w_i$ and $r(y)\geq b(y)$. By \eqref{eq:horo-fractional-reduction}, the new $b$-coordinate from $x_r$ is distributed as $r+Y_s$. The estimate at time $i$ extends to every real $z$ with $1+z$ replaced by $1+z_+$, by \eqref{br:global}. For $d_2\leq d_3$ small, the function $(1+z_+)e^{-(\gamma+d_2/\sqrt{1+i})z}$ at any larger argument is bounded by a fixed multiple of its value at $z$. This follows by bounding $(1+h)e^{-\gamma_- h}$ for $h\geq0$. Applying it at $z+vs+Y_s$ proves the assertion because
\[
 \sup_{0\leq s\leq1,\ \gamma_-\leq q\leq\gamma_++d_2}
 \mathbb E[(1+|Y_s|)e^{-qY_s}]<\infty
\]
by \eqref{br:lap} with slightly larger and smaller exponents. Finally choose $Z$ so that $C_4(1+z)e^{-\gamma_-z}<K_0$ for $z>Z$.
\end{proof}

\subsection{A radial derivative estimate}

The integral in \eqref{eq:logmoment} involves $\omega(s)=a-f(s)/s$ itself. To integrate $\omega(w(t,r))$ with respect to $r$, we need a lower bound on the rate at which $w$ decreases. We first give two kernel estimates.

\begin{lemma}\label{br:shell}
There is $d_4>0$ such that
\begin{equation}\label{br:qdec}
 q_t(d+h)\leq e^{-d_4 h}q_t(d)
 \quad\text{for }d\geq1,\ h\geq0,\ t>0 .
\end{equation}
For the density $k_t(x,R')$ of $r(y)$ under $q_t(d(x,y))\,d\mu(y)$, use its continuous version
\[
 k_t(x,R')=(\sinh R')^{2\rho}
 \int_{\mathbb S^{n-1}}q_t\bigl(d(x,\exp_o(R'\omega))\bigr)\,d\omega
 \quad\text{for }R',t>0.
\] For each $0<\nu<2\rho$,
\begin{equation}\label{br:rad}
 k_t(x,R')\leq C_1 e^{-\nu(r(x)-R')_+}
 \quad\text{for }1\leq t\leq2,\ x\in\HH,\ R'>0 .
\end{equation}
\end{lemma}
\begin{proof}
Write $h_s^{(n)}$ for the classical heat kernel in dimension $n$. By the dimension recurrence of Davies and Mandouvalos \cite[Theorem~2.1]{DM}, also proved in \cite[(1.1)]{YZ},
\[
 -\partial_d h_s^{(n)}(d)=2\pi e^{ns}\sinh(d)\,h_s^{(n+2)}(d)
 \quad\text{for }d,s>0.
\]
Dividing by $h_s^{(n)}(d)$ and applying \eqref{hk:classical-bound} in both dimensions gives a ratio comparable to $(1-e^{-2d})(1+d+s)/s$. For $d\geq1$ this has a strictly positive lower bound. Integration in $d$ followed by subordination proves \eqref{br:qdec}.

By the proof of \eqref{eq:fixed-time-tail}, the constants there can be taken uniform for $1\leq t\leq2$. Indeed, the upper bound uses $\eta_t(s)\leq C_2 t s^{-1-\alpha}$, and the lower bound uses $s\geq t^{1/\alpha}$ for all sufficiently large distances. On bounded distance intervals use continuity and positivity. In particular $q_t(d_1)\leq C_3q_t(d_2)$ if $|d_1-d_2|\leq1$ in this time interval. In the polar integral defining $k_t$, increase $R'$ by any amount in $[0,1]$. The volume factor increases and the distance to $x$ changes by at most one. Integration over this interval gives
\[
 k_t(x,R')\leq C_3P_t\mathbf1_{B_{R'+1}}(x).
\]
Choose coordinates with $x=x_{r(x)}$. Since $b(y)\leq r(y)$, \eqref{eq:horo-fractional-reduction} and \eqref{br:lap} bound this probability by
$\min\{1,\exp(\nu(R'+1-r(x))-tJ(\nu))\}$. This gives \eqref{br:rad}.
\end{proof}

Increase $C_4$ in \eqref{br:profile} so that $w(t,r)\leq C_4\varepsilon$ by \eqref{br:global} and \eqref{br:Ai} and define, for $0<t\leq N$ and $z=r-vt\geq0$,
\begin{equation}\label{br:delta}
 V(t,r)=C_4\varepsilon A_{\lfloor t\rfloor}(1+z)e^{-\gamma z},
 \qquad \delta(t,r)=w(t,r)/V(t,r).
\end{equation}
Thus $0<\delta(t,r)\leq e^{-d_2 z/\sqrt{1+\lfloor t\rfloor}}$ by positivity and \eqref{br:profile}.

\begin{lemma}\label{br:slope}
There exist $C_1,C_2,\varepsilon_0>0$, independent of $N$, such that for $0<\varepsilon\leq\varepsilon_0$ and fixed $0<t\leq N$,
\begin{equation}\label{br:steep}
 -\partial_r w(t,r)\geq C_1\delta(t,r)^{1/4}w(t,r)
\end{equation}
at every point of differentiability with $z=r-vt\geq0$ and
$\min(t,z)\geq C_2(1+\log(1/\delta(t,r)))$.
\end{lemma}
\begin{proof}
Put $i=\lfloor t\rfloor$ and $\delta=\delta(t,r)$. We compare $w(t,r)$ with the contribution from points inside $B_{r-v\tau/2}$ at time $t-\tau$, where $\tau$ is an integer with $1\leq\tau<t$, $v\tau/2\geq2$ and $z\geq Z+1$. We specify $\tau$ below. Write $g=w(t-\tau,\cdot)$, $r_0=r-v\tau/2$ and
\[
 g_1(y)=\min\{g(y),g(x_{r_0})\},\qquad g_2=g-g_1 .
\]
Both functions are radial and nonincreasing, and $g_2$ vanishes outside $\overline B_{r_0}$.

We claim that there are $C_3,d_5>0$ such that
\begin{equation}\label{br:flat}
 e^{a\tau}P_\tau g_1(x_r)\leq C_3 e^{-d_5\tau}V(t,r).
\end{equation}
To prove this, let $Y=Y_\tau+v\tau$. Under $P_\tau$ from $x_r$, the coordinate $b$ has law $r+Y_\tau$. The radial argument of $g$ in $g_1$ is at least $\max\{r_0,b\}$. Relative to $v(t-\tau)$ this last quantity has law $z+\max\{v\tau/2,Y\}$. Apply \eqref{br:profile} and the bounded ratio for larger arguments used in its proof. After changing measure by \eqref{br:path} we obtain
\[
 \frac{e^{a\tau}P_\tau g_1(x_r)}{V(t,r)}
 \leq C_5 \frac{A_{i-\tau}e^{D\tau}}{A_i}
 \mathbb E_\gamma\!\left[(1+\tau+|T_\tau|)
             e^{-\gamma(v\tau/2-T_\tau)_+}\right].
\]
Here we realize $Y_\tau$ as the sum of $\tau$ independent copies of $B$, so that $Y=T_\tau$ on the product space. The two exponential factors depending on $T_\tau$ combine to give
\[
 e^{\gamma T_\tau-\gamma\max\{v\tau/2,T_\tau\}}
 =e^{-\gamma(v\tau/2-T_\tau)_+}.
\]
Also, $A_{i-\tau}e^{D\tau}/A_i=[(1+i)/(1+i-\tau)]^{3/2}\leq(1+\tau)^{3/2}$. On $T_\tau\leq v\tau/4$ the exponential is at most $e^{-\gamma_-c_*\tau/8}$. On the complement use Cauchy--Schwarz and $\mathbb P_\gamma(T_\tau>v\tau/4)\leq C_6e^{-d_6\tau}$, which follows by applying the exponential Markov inequality with a small fixed positive parameter to the centred sum. This proves \eqref{br:flat}.

Choose $M_0$ large, independent of $N,t,\varepsilon$, and set
\[
 \tau=\left\lceil M_0(1+\log(1/\delta))\right\rceil .
\]
By taking $M_0$ sufficiently large we have $v\tau/2\geq2$ and $C_3e^{-d_5\tau}\leq\delta/2$. The conditions $\tau<t$ and $z\geq Z+1$ hold on increasing $C_2$. Since truncation only decreases the solution, $w(t,r)\leq e^{a\tau}P_\tau g(x_r)$. Hence \eqref{br:flat} gives
\begin{equation}\label{br:inner}
 e^{a\tau}P_\tau g_2(x_r)\geq w(t,r)/2 .
\end{equation}

We next estimate the difference across a hyperplane. Let $\sigma$ be reflection in the hyperplane perpendicular to the axis at $x_r$, and let $\Omega_r$ be the half-space containing $o$. In upper half-space coordinates, $\sigma y=e^{-2r}y/|y|^2$, where the norm is Euclidean in all $n$ coordinates, and $\Omega_r=\{|y|>e^{-r}\}$. For a bounded measurable function $\psi$ on $\Omega_r$, let $\widetilde\psi$ be its odd extension across this hyperplane. Put $\mathcal D_0=\mathrm{Id}$ and $\mathcal D_s\psi=(P_s\widetilde\psi)|_{\Omega_r}$ for $s>0$. As in \eqref{eq:reflection-fractional}, $\mathcal D_s$ is a positive semigroup. Set
$W(s,y)=w(s,y)-w(s,\sigma y)$ on $\Omega_r$. Radial monotonicity gives $W\geq0$.
Fix $0<\xi<a$ so small that $\xi M_0\leq1/4$. By \eqref{br:global} and $f'(0)=a$, taking $\varepsilon_0$ small ensures $f'\geq a-\xi$ throughout the range of $w$, including the values before truncation. Thus between consecutive truncations
\[
 W(s_2)\geq e^{(a-\xi)(s_2-s_1)}\mathcal D_{s_2-s_1} W(s_1)
 \quad\text{for }s_1\leq s_2,
\]
where at an integer right endpoint we use the left limit. Indeed, subtract the two mild equations and use variation of constants with $a-\xi$. The remaining integrand is nonnegative by the bound on $f'$ and the positivity of $\mathcal D_s$.

For each integer $j\in(t-\tau,t]$, put $\mathcal L_j(y)=W(j-,y)-W(j,y)$ for $y\in\Omega_r$. The map $s\mapsto\min\{K_0\varepsilon A_j,s\}$ is nondecreasing and $1$-Lipschitz. Since $w(j-,y)\geq w(j-,\sigma y)$, it follows from \eqref{br:global} and Lemma~\ref{br:capupper} that
\[
 0\leq\mathcal L_j(y)\leq w(j-,y)-w(j,y)
 \leq C_7\varepsilon A_j\mathbf1_{\overline B_{vj+Z}}(y)
 \quad\text{for }y\in\Omega_r .
\]
To propagate these losses choose $\gamma_+<\nu<2\rho$ and put
\[
 H(y)=e^{-\nu b(y)}-e^{-\nu b(\sigma y)}\quad\text{for }y\in \Omega_r.
\]
Since $b(\sigma y)-b(y)=2r+2\log|y|\geq2(r-b(y))$, $H$ is positive in $\Omega_r$ and on $\overline B_{vj+Z}\cap \Omega_r$ satisfies
$H\geq(1-e^{-2\nu})e^{-\nu(vt+Z)}$. For $s>0$ extend $\mathcal D_s$ to nonnegative functions by integration against the positive kernel in \eqref{eq:reflection-fractional}. Applying \eqref{eq:horo-fractional-reduction} to $\min(e^{-\nu b},m_0)$ and letting $m_0\to\infty$ gives $P_s e^{-\nu b}=e^{-sJ(\nu)}e^{-\nu b}$ by \eqref{br:lap}. By isometry invariance the same identity holds with $b\circ\sigma$ in place of $b$. Both terms are finite, so subtraction gives $\mathcal D_s H=e^{-sJ(\nu)}H$.

By positivity of $\mathcal D_{t-j}$ and the lower bound on $H$ on the support of $\mathcal L_j$,
\[
 \mathcal D_{t-j}\mathcal L_j
 \leq\frac{C_7\varepsilon A_j}{1-e^{-2\nu}}\,
 e^{\nu(vt+Z)-(t-j)J(\nu)}H
 \quad\text{for } j\in(t-\tau,t]\cap\mathbb Z .
\]
At $j=t$ this uses $\mathcal D_0=\mathrm{Id}$. The sum of the propagated losses contains $\tau$ terms, each multiplied by $e^{(a-\xi)(t-j)}$. Since $i-\tau\leq j\leq i$, \eqref{br:scales} gives $A_j/A_i\leq(1+\tau)^{3/2}$. Iterating the inequality for $W$ and using $\sigma x_{r-h}=x_{r+h}$ yields
\begin{equation}\label{br:reflection}
\begin{split}
 W(t,x_{r-h})\geq {}&
 e^{(a-\xi)\tau}\big[P_\tau g(x_{r-h})-P_\tau g(x_{r+h})\big]\\
 &-C_8\varepsilon A_i(1+\tau)^{5/2}e^{a\tau+\nu(vt+Z)}H(x_{r-h})
 \quad\text{for }0<h<1/2 .
\end{split}
\end{equation}

The contribution of $g_1$ to the difference in brackets is nonnegative by reflection. For $y\in\overline B_{r_0}$ and $|s-r|\leq1/2$, write $d_s=d(x_s,y)$. The hyperbolic cosine rule gives
\[
 \frac{d}{ds}d_s
 =\frac{\cosh s\cosh d_s-\cosh r(y)}{\sinh s\sinh d_s}
 \geq\frac{\cosh d_s-1}{\sinh d_s}
 \geq\tanh(1/2),
\]
since $s\geq r_0+1$ and $d_s\geq1$. Using \eqref{br:qdec} between $d_{r-h}$ and $d_{r+h}$, the difference for $g_2$ is at least
$(1-e^{-2d_4 h\tanh(1/2)})P_\tau g_2(x_r)$. Divide \eqref{br:reflection} by $2h$ and let $h\downarrow0$. By \eqref{br:inner} and $H(x_{r-h})/(2h)\to\nu e^{-\nu r}$ we get
\[
 -\partial_r w(t,r)\geq C_9e^{-\xi\tau} w(t,r)
 -C_{10}\varepsilon A_i(1+\tau)^{5/2}e^{a\tau-\nu z}.
\]
The ratio of the last term to $e^{-\xi\tau}w(t,r)$ is at most
$C_{11}(1+\tau)^{5/2}\delta^{-1}\exp((a+\xi)\tau-(\nu-\gamma_+)z)$.
As $\tau\leq(M_0+1)(1+\log(1/\delta))$, increasing $C_2$ makes this ratio at most $C_9/2$. Finally, since $\tau\leq M_0(1+\log(1/\delta))+1$, $e^{-\xi\tau}\geq e^{-\xi(M_0+1)}\delta^{1/4}$, which proves \eqref{br:steep}.
\end{proof}

\subsection{Summation of the nonlinear terms}

For $0<\varepsilon\leq\varepsilon_0$, reduce $\varepsilon_0$ so that $C_4\varepsilon_0\leq1/2$, with $C_4$ as in \eqref{br:delta}. Put
$\Omega_\varepsilon=\max_{0\leq s\leq C_4\varepsilon}\omega(s)$.
By \eqref{eq:kpp}, $\Omega_\varepsilon\to0$ as $\varepsilon\downarrow0$.
For $0\leq i<N$ define
\begin{equation}\label{br:loss}
 L_i=\int_0^1 e^{a(1-s)}P_{1-s}
 \big[w(i+s)\omega(w(i+s))\big]\,ds.
\end{equation}
We set the integrand to zero at the endpoint $s=1$. Variation of constants gives $w((i+1)-)=e^aP_1 w_i-L_i$. Define $g_i=\min\{w_i,\varepsilon\lambda_i\}$ for $0\leq i\leq N$. Since $g_i\leq\varepsilon\lambda_i$ and $\varepsilon\lambda_{i+1}\leq K_0\varepsilon A_{i+1}$ by \eqref{br:seedest}, we have
\[
 g_{i+1}\geq\Pi_{i+1}(e^a P_1g_i-L_i)
 \quad\text{for }0\leq i<N.
\]
Indeed, the right side is bounded above by each of $w((i+1)-)$, $\varepsilon\lambda_{i+1}$ and $K_0\varepsilon A_{i+1}$ on $\{b\geq v(i+1)\}$ and vanishes elsewhere. Since $g_0=\varepsilon\mathbf1_{D_L}$, iteration gives
\begin{equation}\label{br:sum}
 w_N\geq\varepsilon\lambda_N-
 \sum_{i=0}^{N-1}\mathcal K_{N,i+1}\Pi_{i+1} L_i .
\end{equation}

\begin{lemma}\label{br:losslemma}
If $\mathcal I_f<\infty$ in \eqref{eq:logmoment}, then
\begin{equation}\label{br:small}
 \lim_{\varepsilon\downarrow0}\ \sup_{N\geq N_0}
 \frac1\varepsilon\sum_{i=0}^{N-1}
 (\mathcal K_{N,i+1}\Pi_{i+1}L_i)(x_{vN+1})=0 ,
\end{equation}
where $N_0$ is large enough for \eqref{br:Ai} and Lemma~\ref{br:seed}.
\end{lemma}
\begin{proof}
By \eqref{br:global} and \eqref{br:Ai}, $\|L_i\|_\infty\leq e^a C_4\varepsilon\Omega_\varepsilon$ for $0\leq i<N$. For $i=N-2,N-1$ the operator $\mathcal K_{N,i+1}\Pi_{i+1}$ has norm at most $e^a$ on bounded functions. Thus these two terms together are bounded by $C_5\varepsilon\Omega_\varepsilon$. For $0\leq i\leq N-3$ put $k=N-i-2$, $t=i+s$, $0<s<1$, and
$l_i=1+\min(i,N-i)$. The first $k$ steps backwards from $x_{vN+1}$ end at a point with $b$-coordinate $v(i+2)+y$, $y\geq0$. Keep the restrictions through index $i+2$ and omit $\Pi_{i+1}$, which increases the integral since $L_i\geq0$. Indeed, $\mathcal K_{N,i+1}=\mathcal K_{N,i+2}\Pi_{i+2}e^aP_1$. After dropping $\Pi_{i+1}$, the two free factors $e^aP_1$ and $e^{a(1-s)}P_{1-s}$ combine to give $e^{a(2-s)}P_{2-s}$, where $1<2-s<2$. Under \eqref{br:path}, the first $k$ steps contribute the measure
\[
 e^{Dk+\gamma(y-1)}p_k^+(1,y)\,dy
 \quad\text{for }y\geq0.
\]
The radial distance at index $i+2$ is at least $v(i+2)+y$. By \eqref{br:rad}, the density at radius $vt+z$ after the free evolution is bounded by
$C_6e^{-\nu(y-z)_+}$ for $z>-vt$, with $\gamma_+<\nu<2\rho$. This bound is uniform in the horizontal coordinate. The factor $e^{a(2-s)}$ is bounded by $e^{2a}$.

For $z\geq0$ write $\delta=\delta(t,vt+z)$, so that
$w(t,vt+z)=C_4\varepsilon A_i(1+z)e^{-\gamma z}\delta$.
The product $e^{\gamma(y-z)-\nu(y-z)_+}$ is at most $e^{-d_7|y-z|}$ for $d_7=\min(\gamma_-,\nu-\gamma_+)>0$. Thus by \eqref{br:kill},
\begin{equation}\label{br:convol}
 \int_0^\infty p_k^+(1,y)e^{-d_7|y-z|}\,dy
 \leq \frac{C_7(1+z)}{(1+k)^{3/2}}
       e^{-d_8 z/\sqrt{1+k}}
 \quad\text{for } z\geq0.
\end{equation}
Indeed, take $0<d_8<\min(C_3',d_7/2)$, where $C_3'$ denotes the exponential constant in \eqref{br:kill}, and use $z\leq1+|y-1|+|y-z|$ and $1+y\leq(1+z)(1+|y-z|)$. For $z<0$ use \eqref{br:global} and
$e^{\gamma y-\nu(y-z)}\leq e^{-d_7y+\nu z}$. Integration in $y,z$ then costs at most $C_8\varepsilon\Omega_\varepsilon e^{Dk} A_i(1+k)^{-3/2}$.
Since $i+k=N-2$, the coefficient below equals
$A_Ne^{-2D}[(1+N)/((1+i)(1+k))]^{3/2}$. Now $1+k=N-i-1\geq(1+N-i)/2$ for $i\leq N-3$. Using $A_N\asymp1$ gives
\[
 \frac{e^{Dk}A_i}{(1+k)^{3/2}}\leq C_9 l_i^{-3/2}
 \quad\text{for }0\leq i\leq N-3 .
\]
Consequently, after division by $\varepsilon$, the contribution from negative $z$ is $O(\Omega_\varepsilon)$, and that from $z\geq0$ is at most
\begin{equation}\label{br:cost}
 C_{10}\sum_{i=0}^{N-3}l_i^{-3/2}\int_0^1\!\!\int_0^\infty
 (1+z)^2 e^{-d_8 z/\sqrt{1+k}}\delta(t,vt+z)\,
 \omega(w(t,vt+z))\,dz\,ds .
\end{equation}

Fix $i,s$ in \eqref{br:cost}. On the set where
$\min(t,z)<C_2(1+\log(1/\delta))$, with $C_2$ from Lemma~\ref{br:slope}, we have
\[
 \delta\leq C_{11} \exp\left(-\frac{\min(i,z)}{2C_2}
                     -\frac{d_2 z}{2\sqrt{1+i}}\right).
\]
Here we combined the defining inequality of the set with \eqref{br:profile}. The integral of $(1+z)^2$ times this bound is uniform in $i$. On $z\leq i$ use the first exponential, and on $z>i$ the integral is at most $C_{12}e^{-i/(2C_2)}(1+i)^{3/2}$. Since each $l_i$ occurs at most twice, this part of \eqref{br:cost} is $O(\Omega_\varepsilon)$.

To estimate the integral on the remaining set, define $y$ on the entire half-line by
\[
 y(z)=\log\frac{C_4\varepsilon}{w(t,vt+z)}
 =\gamma z-\log(1+z)-\log A_i+\log(1/\delta)
 \quad\text{for }z\geq0 .
\]
By radial monotonicity and the choice of $C_4$, $y$ is nonnegative and nondecreasing. Write $\mathcal E_t$ for the set of $z\geq0$ satisfying $\min(t,z)\geq C_2(1+\log(1/\delta))$. By \eqref{br:steep}, $y'(z)\geq C_{13}\delta^{1/4}$ for almost every $z\in \mathcal E_t$. By \eqref{br:Ai} we also have
\begin{equation}\label{br:y}
 z\leq C_{14}(1+y(z)),\qquad
 y(z)\leq\gamma_+ z+C_{15}+\tfrac32\log l_i+\log(1/\delta).
\end{equation}
In the first bound we used $\log(1+z)\leq\gamma_- z/2+C_{16}$. On $\mathcal E_t$ use $\delta^{1/4}\leq y'/C_{13}$ almost everywhere and $\delta^{1/2}\leq e^{-d_2 z/(2\sqrt{1+i})}$ by \eqref{br:profile}. Since $\min(1+i,1+k)\leq l_i$, putting $d_9=\min(d_8,d_2/2)$ gives
\begin{align*}
 e^{-d_8 z/\sqrt{1+k}}\delta
 &\leq C_{17} y'(z)\,\delta^{1/4} e^{-d_9 z/\sqrt{l_i}}\\
 &\leq C_{18} y'(z)e^{-d_{10} y(z)/\sqrt{l_i}}.
\end{align*}
For the last step take $d_{10}\leq\min(1/4,d_9/\gamma_+)$ and apply the second inequality in \eqref{br:y}, using boundedness of $(\log l_i)/\sqrt{l_i}$.

The required change of variables uses only monotonicity. For any open interval $(a_1,a_2)$ the inverse image under $y$ is an interval, possibly empty, on which the integral of $y'$ is bounded by the total increase of $y$, hence by $a_2-a_1$. Here and below we assign the derivative value zero on the null set where it fails to exist. Summation over disjoint intervals and outer regularity of Lebesgue measure give the same domination for every Borel set. By approximation with simple functions we obtain
\[
 \int_{\mathcal E_t}\psi(y(z))y'(z)\,dz
 \leq\int_0^\infty\psi(u)\,du
 \quad\text{for all Borel }\psi\colon[0,\infty)\to[0,\infty].
\]
Using this bound in \eqref{br:cost} with \eqref{br:y} and $w(t,vt+z)=C_4\varepsilon e^{-y(z)}$, and counting each $l_i$ at most twice, we bound the remaining contribution by
\[
 C_{19}\int_0^\infty (1+y)^2\omega(C_4\varepsilon e^{-y})
 \sum_{l=1}^\infty l^{-3/2}e^{-d_{10}y/\sqrt l}\,dy.
\]
The sum is bounded by $C_{20}/(1+y)$. For $y\geq1$, use $e^{-s}\leq C_{21}s^{-2}$ for $l\leq y^2$ with $s=d_{10}y/\sqrt l$, and sum $l^{-3/2}$ for $l>y^2$. Hence the integral is at most
\[
 C_{22}\int_0^{C_4\varepsilon}
 \left(1+\log\frac{C_4\varepsilon}{u}\right)\omega(u)\,\frac{du}{u}.
\]
For $0<u\leq C_4\varepsilon\leq1/2$ the weight in parentheses is at most $(1+1/\log 2)\log(1/u)$. The integral therefore tends to zero by \eqref{eq:logmoment}. All estimates are uniform in $N$, which proves \eqref{br:small}.
\end{proof}

\begin{proposition}\label{br:lower}
Suppose $\mathcal I_f<\infty$. For every $\theta_1\in(0,1)$ there are $C_1,T_1>0$ such that
\begin{equation}\label{br:lowerstrict}
 u(t,x)>\theta_1\quad\text{for }t\geq T_1,\ r(x)\leq R_*(t)-C_1 .
\end{equation}
\end{proposition}
\begin{proof}
Let $\eta_0>0$ be the lower bound for $\lambda_N(x_{vN+1})$ in \eqref{br:seedest}. By Lemma~\ref{br:losslemma}, the sum in \eqref{br:sum} at $x_{vN+1}$ is at most $\varepsilon\eta_0/2$ for all $N\geq N_0$ once $\varepsilon$ is small enough. Moreover, by \eqref{eq:linear-sandwich},
\[
 u(s,x)\geq \|u_0\|_1\min_{\substack{1\leq h\leq2\\0\leq d\leq R+R_0}}q_h(d)>0
 \quad\text{for }1\leq s\leq2,\ x\in B_R .
\]
We may therefore fix $\varepsilon$ so that the sum satisfies the stated bound and $u(s,\cdot)\geq w_0$ for $1\leq s\leq2$. Put $\eta=\varepsilon\eta_0/2$. By \eqref{br:sum}, $w_N(x_{vN+1})\geq\eta$. Since $w_N$ is radially nonincreasing and $w_N\leq\mathcal S_N w_0$, comparison yields
\[
 u(N+s,x)\geq\eta
 \quad\text{for }N\geq N_0,\ 1\leq s\leq2,\ r(x)\leq R_*(N)+1.
\]
Choose $T,R_1>0$ by \eqref{eq:finite-time-ode-approximation} so that the solution from $\eta\mathbf1_{B_{R_1}}$ exceeds $\theta_1$ at $o$ at time $T$. For each sufficiently large $t$ write $t=N+s+T$ with $1\leq s<2$ and integer $N$. Since $R_*(t)-R_*(N)\leq c_*(T+2)$, the ball $B_{R_1}(x)$ lies in $B_{R_*(N)+1}$ whenever $r(x)\leq R_*(t)-R_1-c_*(T+2)$. Comparison after an isometry sending $o$ to $x$ gives \eqref{br:lowerstrict}.
\end{proof}

\subsection{The upper bound}

Let $\mathcal T_s$ be the solution map of \eqref{eq:horo-mild} on $\RR$ for measurable data with values in $[0,1]$. By Lemma~\ref{lem:horo-reduction}, comparison and continuity at positive times apply to
\[
 G(t,z)=(\mathcal T_t\mathbf1_{(-\infty,0]})(z)
 \quad\text{for }t\geq0,\ z\in\RR .
\]
Then $G(t,\cdot)$ is nonincreasing by translation invariance. For any $x\in\HH$ choose coordinates with $o=(0,1)$ and $x=x_{r(x)}$. Since $b\leq r$ and $u_0$ vanishes outside $B_{R_0}$, comparison gives
\begin{equation}\label{br:major}
 u(t,x)\leq G(t,r(x)-R_0)\quad\text{for }t>0,\ x\in\HH .
\end{equation}

\begin{proposition}\label{br:upper}
There is a constant $C_1>0$ such that
\begin{equation}\label{br:up}
 G(t,R_*(t)+x)\leq C_1(1+x_+)e^{-\beta_*x}
 \quad\text{for }t\geq0,\ x\in\RR .
\end{equation}
\end{proposition}
\begin{proof}
Write $\beta=\beta_*$, $c=c_*$ for this proof. First take integer $N\geq1$ and $x\geq0$. From $\mathcal T_1 g\leq e^a Q_1g$ and $G\leq1$, iterate the inequality backwards from $R_*(N)+x$. Stop when the position at time index $N-k$ is at most $R_*(N-k)$. In terms of the walk with increments $X=B+c$, put
\[
 d_k=\ell\log\frac{N+1}{N-k+1}-x,\qquad
 \tau=\inf\{1\leq k\leq N:T_k\leq d_k\},
\]
where the infimum of the empty set is $+\infty$. Indeed the position at step $k$ equals $R_*(N)+x+T_k-ck$. If $\tau>N$, the final position is positive and the initial function vanishes there. For clarity, let $Z_k^*=R_*(N)+x+T_k-ck$ and use the filtration generated by the first $k$ increments. Under $\mathbb P$, the bounded process $e^{ak}G(N-k,Z_k^*)$, $0\leq k\leq N$, is a submartingale by $\mathcal T_1 g\leq e^a Q_1g$. Optional sampling at $\tau\wedge N$, followed by \eqref{br:path} with $v=c$, $\gamma=\beta$ and $D=0$, gives
\begin{equation}\label{br:hit}
 G(N,R_*(N)+x)\leq\sum_{k=1}^N e^{ak}\mathbb P(\tau=k)
 =\sum_{k=1}^N\mathbb E_\beta[e^{\beta T_k}\mathbf1_{\{\tau=k\}}].
\end{equation}

For integers $l\geq0$ restrict the $k$th term to $d_k-l-1<T_k\leq d_k-l$. We bound the probability of this event together with $\tau=k$. Put $p=\lfloor k/3\rfloor$. The first $p$ increments satisfy $x+T_i\geq0$ for $1\leq i\leq p$. For the reversed last $p$ increments,
\[
 T_{k-i}-T_k>d_{k-i}-d_k
 =-\ell\log\left(1+\frac{i}{N-k+1}\right)
 \geq-\ell\log(1+i)\quad\text{for }1\leq i\leq p .
\]
These restrictions concern independent blocks. Given the two blocks, the sum in the middle must lie in an interval of length one. By \eqref{br:surv} for the two signs and the free density bound in its proof, the joint probability is at most $C_2(1+x)(1+k)^{-3/2}$. For $k=1,2$ use the same bound with a larger constant. Summing $e^{\beta(d_k-l)}$ times this estimate over $l$ and using $\ell\beta=3/2$ gives
\[
 G(N,R_*(N)+x)\leq C_3(1+x)e^{-\beta x}
 \sum_{k=1}^N\frac{(1+N)^{3/2}}{(1+k)^{3/2}(1+N-k)^{3/2}} .
\]
By \eqref{br:convolution}, this proves \eqref{br:up} at integer times. For $x<0$ and for $N=0$ use $G\leq1$ and the initial function.

Finally, for $0\leq s<1$ apply $G(N+s,\cdot)\leq e^{as}Q_sG(N,\cdot)$. The differences $R_*(N+s)-R_*(N)$ are bounded independently of $N$, and $\sup_{0\leq s\leq1}\mathbb E[(1+|Y_s|)e^{-\beta Y_s}]<\infty$ by \eqref{br:lap}. Substitution gives \eqref{br:up} for all times.
\end{proof}

\subsection{Necessity of the integral condition}

We show that $\limsup_{t\to\infty}G(t,R_*(t)+x)>0$ at one point $x\in\RR$ implies $\mathcal I_f<\infty$. In this subsection put $\beta=\beta_*$ and $c=c_*$. For $t\geq0$ let $G_t(x)=G(t,R_*(t)+x)$ and set
\[
 g(x)=\limsup_{t\to\infty}G_t(x),\qquad H(x)=e^{\beta x}g(x)
 \quad\text{for } x\in\RR .
\]
Let $X=B+c$ under $\mathbb P_\beta$ and write $(\mathcal P \varphi)(x)=\mathbb E_\beta \varphi(x+X)$ for continuous functions $\varphi$ of at most polynomial growth. By \eqref{br:tilt}, $\mathbb E_\beta X=0$ and $a=\beta c+J(\beta)$.

\begin{lemma}\label{br:convex}
If $g$ is positive at some point, then
\begin{equation}\label{br:necessarytail}
 H(x)\asymp 1+x\quad\text{for all sufficiently large }x,
 \qquad 0\leq\mathcal P H-H\in L^1(\RR).
\end{equation}
\end{lemma}
\begin{proof}
For $s>0$ denote the density of $Y_s$ by $\pi_s$. The Gaussian mixture in \eqref{eq:horo-random-variable} gives
\begin{equation}\label{br:weightedpi}
 \sup_y e^{-q y}\pi_s(y)
 \leq \mathbb E[(4\pi S_s)^{-1/2}e^{-q(2\rho-q)S_s}]<\infty
 \quad\text{for }0\leq q\leq2\rho .
\end{equation}
This follows by completing the square and using $\mathbb E[S_s^{-1/2}]=s^{-1/(2\alpha)}\mathbb E[S_1^{-1/2}]<\infty$ from Section~\ref{sec:kernel}. For a nonincreasing function $\varphi$ with values in $[0,1]$, the integral of $\varphi(y)-\varphi(y+d)$ over $\RR$ is at most $d$ for $d>0$, by integration first on finite intervals. Apply \eqref{eq:mild-lipschitz} with $Q_1$ to translates of $G(t-1,\cdot)$. By \eqref{br:weightedpi}, $G_t$ is Lipschitz with constant $e^M\|\pi_1\|_\infty$ for $t\geq1$, where $M=\max_{[0,1]}|f'|$. Hence $g$ is continuous and nonincreasing.

Since $R_*(t)-R_*(t-1)\to c$, the semigroup property and comparison yield
\begin{equation}\label{br:limsup}
 g(x)\leq(\mathcal T_1g)(x+c)\leq e^a Q_1g(x+c)
 \quad\text{for }x\in\RR .
\end{equation}
Indeed $G_t(x)=(\mathcal T_1G_{t-1})(x+R_*(t)-R_*(t-1))$, and replacing the argument by $x+c$ gives an error tending to zero by the Lipschitz bound. The positive part of $\mathcal T_1 G_{t-1}-\mathcal T_1g$ is bounded by $e^M Q_1(G_{t-1}-g)_+$ by comparing with the pointwise maximum of the initial functions. For each $y\in\RR$, $(G_{t-1}(y)-g(y))_+\to0$ by the definition of $g$. Since these differences are at most one, dominated convergence for the law of $Y_1$ proves \eqref{br:limsup}. By \eqref{br:lap} and $a-J(\beta)=\beta c$, we have $e^{\beta x+a}Q_1 g(x+c)=\mathcal P H(x)$. Thus \eqref{br:up} and \eqref{br:limsup} give
\[
 0\leq H(x)\leq\min\{e^{\beta x},C_1(1+x_+)\},
 \qquad H(x)\leq\mathcal P H(x)\quad\text{for }x\in\RR.
\]

Choose a twice continuously differentiable function $F$ on $\RR$ with $F''=H$, $F(0)=F'(0)=0$. Taylor's formula gives
\begin{equation}\label{br:aver}
 W(x):=\mathcal P F(x)-F(x)=
 \mathbb E_\beta\left[X^2\int_0^1(1-s)H(x+sX)\,ds\right]
 \quad\text{for }x\in\RR .
\end{equation}
The exponential moments of $X$ and the growth bound on $H$ justify two differentiations of $\mathcal P F$. Thus $W''=\mathcal P H-H\geq0$. By \eqref{br:aver}, $W\geq0$, $W(x)\leq C_2(1+x_+)$, and $W(x)\to0$ as $x\to-\infty$ by dominated convergence. Since $H$ is continuous and positive somewhere and $X$ has a positive density, $W$ is positive somewhere. The limit of $W$ at $-\infty$ and monotonicity of $W'$ give $W'(-\infty)=0$. A secant through a point with $W>0$ and a sufficiently distant point to its left has positive slope. Hence $W'$ is bounded below by a positive constant on a right half-line. The linear upper bound on $W$ bounds $W'$ from above, so $0<W'(+\infty)<\infty$. Consequently $\int_{\RR} W''(x)\,dx=W'(+\infty)$ and $W(x)\geq C_3x$ for large $x$.

To pass the last estimate to $H$, choose $L>0$ so large that the contribution of $|X|>L$ in \eqref{br:aver} is at most $C_3x/2$ for $x\geq1$. This is possible by the bound $H(x+sX)\leq C_1(1+x+|X|)$. On $|X|\leq L$, the monotonicity of $g$ implies $H(x+sX)\leq e^{2\beta L}H(x-L)$. Substitution in \eqref{br:aver} proves the lower bound in \eqref{br:necessarytail}.
\end{proof}

\begin{proposition}\label{br:necessary}
If $g$ is positive at some point, then $\mathcal I_f<\infty$.
\end{proposition}
\begin{proof}
Write $\mathcal U(s,y)=(\mathcal T_sg)(y)$ and $\Psi_s(y)=\mathcal U(s,y)\omega(\mathcal U(s,y))$ for $0<s\leq1$, $y\in\RR$. By \eqref{br:limsup} and variation of constants,
\[
 \mathcal P H(x)-H(x)\geq
 \int_0^1 e^{\beta x+a(1-s)}(Q_{1-s}\Psi_s)(x+c)\,ds
 \quad\text{for }x\in\RR .
\]
Integrate over $x$ and substitute $y=x+c+Y_{1-s}$. By Tonelli's theorem the integrals may be interchanged since $\Psi_s\geq0$. In view of \eqref{br:lap} and $a-J(\beta)=\beta c$, the factor multiplying $e^{\beta y}\Psi_s(y)$ is
\[
 e^{-\beta c+a(1-s)}\mathbb E e^{-\beta Y_{1-s}}
 =e^{-\beta c+(a-J(\beta))(1-s)}
 = e^{-\beta cs}
 \quad\text{for }0<s<1.
\]
Thus Lemma~\ref{br:convex} gives
\[
 \int_0^1 e^{-\beta cs}\int_{\RR}e^{\beta y}\mathcal U(s,y)\omega(\mathcal U(s,y))\,dy\,ds<\infty .
\]
Fix $s\in(0,1)$ for which the inner integral is finite, and write $V(y)=\mathcal U(s,y)$. By $Q_sg\leq V\leq e^{as}Q_sg$, \eqref{br:necessarytail} and \eqref{br:lap}, there are $C_1,C_2>0$ with
\begin{equation}\label{br:V}
 C_1(1+y)e^{-\beta y}\leq V(y)\leq C_2(1+y)e^{-\beta y}
 \quad\text{for all sufficiently large }y .
\end{equation}
For the lower bound restrict to $0\leq Y_s\leq1$. For the upper bound use $H(z)\leq C_3(1+z_+)$ for all $z$ and $\mathbb E[(1+|Y_s|)e^{-\beta Y_s}]<\infty$.

We also need $|V'|\leq C_4 V$ almost everywhere on a right half-line. For $0<d\leq1$, the translation estimate gives
\[
 0\leq V(y)-V(y+d)\leq e^{Ms}
 \int_{\RR}\pi_s(z)[g(y+z)-g(y+d+z)]\,dz .
\]
Choose $d_0>0$ with $0<\beta-d_0<\beta+d_0<2\rho$. By \eqref{br:weightedpi}, $\pi_s(z)\leq C_5e^{\beta z-d_0|z|}$. On $[j,j+1]$, $j\in\mathbb Z$, the integral of the bracket is at most $d\,g(y+j)$. Since $g(y+j)\leq C_6(1+(y+j)_+)e^{-\beta(y+j)}$, summation gives
\[
 0\leq V(y)-V(y+d)\leq C_7d(1+y_+)e^{-\beta y}
 \quad\text{for }y\in\RR,\ 0<d\leq1 .
\]
Thus $V$ is locally Lipschitz, and \eqref{br:V} proves the derivative bound. Choose $y_0$ so large that $0<V(y)\leq1/2$ and $\log(1/V(y))\leq C_8(1+y)$ for $y\geq y_0$. The function $V$ is nonincreasing by comparison with its translates. For each $Y>y_0$, it is absolutely continuous on $[y_0,Y]$ and $V(Y)>0$. Applying the chain rule there to a primitive of $u\mapsto\log(1/u)\omega(u)/u$ and using $1+y\leq C_1^{-1}e^{\beta y}V(y)$ from \eqref{br:V}, we obtain
\begin{align*}
 \int_{V(Y)}^{V(y_0)}\log(1/u)\omega(u)\,\frac{du}{u}
 &=\int_{y_0}^Y \log(1/V(y))\omega(V(y))\frac{-V'(y)}{V(y)}\,dy\\
 &\leq C_9\int_{y_0}^Y e^{\beta y}V(y)\omega(V(y))\,dy
 \quad\text{for }Y>y_0.
\end{align*}
Let $Y\to\infty$. Since $V(Y)\to0$, the choice of $s$ and continuity of $\omega$ away from zero prove $\mathcal I_f<\infty$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:log-upper}]
Under $\mathcal I_f<\infty$, Proposition~\ref{br:lower} gives \eqref{eq:nonlinear-log-lower}, uniformly for all levels up to $\theta_1$. For the upper bound, choose $C_2>R_0$ so large that the right side of \eqref{br:up} is strictly less than $\theta_0$ whenever $x\geq C_2-R_0$. By \eqref{br:major} this gives \eqref{eq:nonlinear-log-upper}. When $\mathcal I_f<\infty$, continuity along each geodesic ray from $o$ gives a point of $\Gamma_\theta(t)$ on that ray for every $\theta\in[\theta_0,\theta_1]$ and all sufficiently large $t$. By \eqref{eq:nonlinear-log-lower} and \eqref{eq:nonlinear-log-upper}, all such level sets lie in the annulus $R_*(t)-C_1<r(x)<R_*(t)+C_2$. Since $\log(1+t)-\log t\to0$, this proves \eqref{br:location}.

If $\mathcal I_f=\infty$, Proposition~\ref{br:necessary} gives $g\equiv0$. Hence for every fixed $L>0$,
\[
 \sup_{r(x)\geq R_*(t)-L}u(t,x)
 \leq G(t,R_*(t)-L-R_0)\longrightarrow0
 \quad\text{as }t\to\infty
\]
by \eqref{br:major} and monotonicity of $G(t,\cdot)$. This proves \eqref{br:behind}. In particular, a lower inclusion with a bounded shift at even one positive level implies $\mathcal I_f<\infty$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{br:example}]
Write $L_s=\log(e/s)$ for $0<s\leq1$. Then
$f_p'(s)=a(1-L_s^{-p}-pL_s^{-p-1})$ tends to $a$ at zero, and
\[
 f_p''(s)=-\frac{ap}{sL_s^{p+2}}(L_s+p+1)<0
 \quad\text{for }0<s<1 .
\]
Together with \eqref{br:fp} this proves concavity and \eqref{eq:kpp}. By the substitution $z=L_s$, the integral in \eqref{eq:logmoment} is
$a\int_{1+\log 2}^\infty(z-1)z^{-p}\,dz$, finite exactly when $p>2$.

For the quantitative bound, fix a final time $t>0$, and set $\varepsilon_t=e^{-2at}$ and $\delta_t=a(1+2at)^{-p}$. For $\varepsilon_t\leq s\leq1$ we have $a-f_p(s)/s\geq\delta_t$. For $0\leq s<\varepsilon_t$ use $f_p(s)\leq as$. Hence
\[
 f_p(s)\leq(a-\delta_t)s+\delta_t\varepsilon_t\quad\text{for }0\leq s\leq1.
\]
With $t$ fixed, the constant source contributes at most
$\delta_t\varepsilon_t\int_0^t e^{(a-\delta_t)(t-s)}\,ds\leq at e^{-at}$, since $P_s1=1$. Variation of constants with coefficient $a-\delta_t$ therefore gives
\[
 u(t,x)\leq e^{(a-\delta_t)t}P_tu_0(x)+at e^{-at}
 \leq C_1\exp\!\big(\beta_*(c_*t-r(x))-\delta_t t\big)+at e^{-at}.
\]
The last inequality follows from $u_0\leq(\cosh R_0)^{\beta_*} W_{\beta_*}$, \eqref{hk:weight-bound} and $a-J(\beta_*)=\beta_* c_*$. If $0<p<1$, then $\delta_t t\to\infty$. At $r(x)\geq c_*t-\delta_t t/(2\beta_*)$ the right side tends to zero uniformly. This proves \eqref{br:counter}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:radial-levels}]
By Lemma~\ref{lem:strict-radial}, $U(t,\cdot)$ is continuous and decreases strictly to zero. Hence for $0<\theta<U(t,0)$ it takes the value $\theta$ at exactly one radius, which by definition is $R_\theta(t)$. This gives \eqref{eq:radial-levels}. By \eqref{eq:inner-spreading}, $U(t,0)\to1$ as $t\to\infty$. For each fixed $\theta\in(0,1)$, \eqref{eq:level-radius-limit} on $\partial B_{R_\theta(t)}$ gives $R_\theta(t)/t\to c_*$, and \eqref{eq:nonlinear-log-upper} with $\theta_0=\theta$ yields $R_\theta(t)\leq R_*(t)+C_2$ for all sufficiently large $t$. By \eqref{br:location}, $\mathcal I_f<\infty$ gives $R_\theta(t)=R_*(t)+O(1)$. If $\mathcal I_f=\infty$, \eqref{br:behind} gives $R_\theta(t)<R_*(t)-L$ eventually for every $L>0$.
\end{proof}

\end{document}